\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,array,booktabs}
\usepackage[textwidth=139mm,textheight=214mm,centering,headheight=16pt,headsep=7mm,footskip=10mm]{geometry}
\usepackage{microtype,fancyhdr,tikz,multicol}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\definecolor{ink}{RGB}{24,54,81}
\definecolor{pine}{RGB}{0,99,84}
\definecolor{rust}{RGB}{165,68,36}
\hypersetup{pdftitle={Finite sums under analytic changes of variable},pdfauthor={},pdfcreator={LaTeX},pdfsubject={Real analysis and geometric measure theory},colorlinks=true,linkcolor=ink,citecolor=pine,urlcolor=pine,bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\id}{\mathrm{id}}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\E}{\mathcal E}

\newcommand{\K}{\mathcal K}

\newcommand{\SSS}{\mathcal S}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Finite sums under analytic changes of variable\par}
\end{center}

\begin{abstract}
Which compact metric spaces admit a copy in the line whose image
under a suitable real analytic diffeomorphism lies in any given
measurable set of positive measure? We prove that these are exactly
the spaces of finite Cantor--Bendixson height. The necessity holds
even for nonconstant analytic maps with critical points.

Inside any nonempty perfect set one can choose a copy $A$ for which
every finite list of sums of unary analytic images of $A$ embeds
simultaneously. One change of variable acts after addition. It can
be an affine map composed with the identity plus a small entire
perturbation whose smooth Fourier density is supported in any
prescribed pair of opposite open intervals.

For infinite $A$ as above and analytic $F$ on an open box about
$A^d$, put $S=F(A^d)$. Universality of $S-S+S-S$ under analytic diffeomorphisms
is equivalent to additive separation of the variables in $F$. We identify the
Denjoy--Carleman threshold for the input functions. We also give
intrinsic tests for all finite linear sums of a fixed compact set
when a modulus of continuity is imposed on the derivative of the
change of variable.
\end{abstract}



\bigskip
\noindent{\large\bfseries\color{ink}Contents}
\makeatletter
\begingroup
\small
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.8em}}
\setlength{\columnsep}{1.8em}
\begin{multicols}{2}
\@starttoc{toc}
\end{multicols}
\endgroup
\makeatother
\clearpage

\section[The results]{The results and the order of the quantifiers}\label{intro}

Let $A$ be a convergent sequence with its limit included. If $A$ is
chosen sufficiently thinly, can one place all of
\[
              A,\qquad A+A,\qquad
              \{\exp(x)-y^3:x,y\in A\}
\]
inside an arbitrary measurable set of positive measure by one analytic
change of variable? The answer is yes. One may specify an arbitrarily
narrow frequency interval, far from zero, for the positive frequencies
of the perturbation of a similarity. Yet the analogous requirement
with the product set in place of the exponential and cubic sum fails
as soon as we include a certain signed sum of four copies of that
product set. The distinction depends on the way the variables enter
the expression.

For a class of maps $\mathcal F$, a set $S\subset\R$ is
\emph{universal for $\mathcal F$} if for every Lebesgue measurable
$E\subset\R$ with $|E|>0$ there is $f\in\mathcal F$ such that
$f(S)\subset E$. We use $|\cdot|$ for Lebesgue measure and also for
absolute value. In the positive results it suffices, by inner
regularity, to consider compact targets of positive measure. We say
that $S$ is \emph{avoidable} for $\mathcal F$ if for every $\xi>0$
there is a compact $E\subset[0,1]$ with $|E|>1-\xi$ containing no
such image. The maps under consideration will always be specified.
When a map is only locally defined its domain must include an open
interval containing $S$.

A sum of sets always permits independent choices of the points. In
particular $A+A$ need not equal $2A=\{2x:x\in A\}$. Call
\begin{equation}\label{sum}
             g_1(A)+\dots+g_b(A),\qquad b\ge1,
\end{equation}
a sum of unary images. Here each $g_j$ is defined on an open interval
containing $A$. The intervals may differ. Constants, signs, repeated
functions and arbitrary real scalar coefficients are allowed, by
incorporating them in the functions.

\subsection{Topology and spectrum}

Write $X^{(0)}=X$ and let $X^{(j+1)}$ consist of the nonisolated
points of $X^{(j)}$, with the relative topology. Finite height means
$X^{(k)}=\varnothing$ for some finite $k$. A perfect subset of the
line will mean a closed set with no isolated points.

We normalize the Fourier integral by writing
\[
        \mathcal I b(z)=\int_{\R}e^{itz}b(t)\dd t .
\]
Let $J$ be any nonempty bounded open subinterval of $(0,\infty)$,
and let $\Omega=J\cup(-J)$. We call $u=\mathcal I b$ an admissible
perturbation for $(J,\eps)$ if
\begin{equation}\label{adm}
  b\in C_c^\infty(\Omega),\quad b(-t)=\overline{b(t)},\quad
  \|b\|_1<\eps,\qquad \|u'\|_\infty<1/2
\end{equation}
where the last norm is on the line. It is convenient to include the
zero perturbation. These conditions imply that
\begin{equation}\label{maps}
              f(x)=a+\lambda(x+u(x)),\qquad \lambda>0,
\end{equation}
is an increasing real analytic diffeomorphism onto $\R$. Indeed, $u$
is real, bounded and entire, with derivative small on the line.
The inverse is real analytic by the local inverse theorem. No complex
univalence is required. Integration by parts shows that $u$ is rapidly
decreasing on the line with all derivatives. If $\sigma=\sup J$,
then
\begin{equation}\label{entire}
 |u^{(j)}(x+iy)|\le \eps \sigma^j e^{\sigma|y|}
                 \qquad(j\ge0,\ x,y\in\R).
\end{equation}

\begin{thm}[Analytic universality]\label{main}
For a nonempty compact metric space $X$ the following are equivalent.
\begin{enumerate}
\item Some homeomorphic copy of $X$ in the line is universal for
nonconstant real analytic functions.
\item $X$ has finite height.
\item In every nonempty perfect subset of the line there is a
homeomorphic copy $A$ of $X$ with the following property. For every
finite union $S$ of sets \eqref{sum} with real analytic inputs, every
measurable $E$ of positive measure, every $J$ as above and every
$\eps>0$, there exists a single map \eqref{maps} satisfying
\eqref{adm} with $f(S)\subset E$.
\end{enumerate}
In (3), given any finite $Z\subset\R\setminus S$ and any integer
$m\ge0$, one can also impose
\[
                 u^{(i)}(z)=0\qquad (z\in Z,\ 0\le i\le m).
\]
If (2) fails, every compact copy in the line is avoidable for the
maps in (1).
\end{thm}

The extra jet conditions impose agreement with the final affine map
at specified exterior points. Both $a$ and $\lambda$ are free. For
example, the theorem does not prescribe a value in the target before
choosing the map. The copy $A$ is chosen before the analytic inputs,
the list of sums, the target, the frequency interval and the jet data.

\subsection{The test for a mixed function}

Write $\Delta S=S-S$ and $D(S)=\Delta S+\Delta S$.
We call $F$ on a product of open intervals \emph{additively
separable} if
\[
                   F(x_1,\ldots,x_d)=\sum_{j=1}^d g_j(x_j)
\]
there. The functions can be taken to have the regularity of $F$ by
freezing the other variables. For $C^2$ functions the equivalent
differential test is vanishing of every mixed second derivative.

A modulus $\omega$ in this paper is continuous, nondecreasing and
concave on $[0,\infty)$, with $\omega(0)=0$ and $\omega(t)>0$ for
$t>0$. In $C^{1,\omega}$ the derivative has modulus at most a
constant times $\omega$ on each compact interval. This includes
$C^{1,\alpha}$ for $0<\alpha\le1$ with $\omega(t)=t^\alpha$.

\begin{thm}[Mixed variables]\label{mixed}
Let $A$ be an infinite copy constructed for Theorem~\ref{main}(3).
For a real analytic $F$ on an open box containing $A^d$, put
$S=F(A^d)$. The following are equivalent.
\begin{enumerate}
\item $F$ is additively separable on the box.
\item Every finite real linear sum of copies of $S$ is universal
for the maps \eqref{maps} with any prescribed $(J,\eps)$.
\item $D(S)$ is universal for real analytic diffeomorphisms.
\item $D(S)+S$ is universal for nonconstant real analytic maps.
\end{enumerate}
For any infinite compact $A$ in the line, if $F$ is not additively
separable, $D(S)$ is avoidable for $C^{1,\omega}$ diffeomorphisms
for every fixed $\omega$. In the same situation $D(S)+S$ is
avoidable for nonconstant real analytic maps.
\end{thm}

For example, take $F(x,y)=xy$. The test distinguishes $AA-AA+AA-AA$
from every finite real linear sum of powers
$\{x^j:x\in A\}$. The distinction is present even on a sequence
converging superexponentially fast. The theorem places no restriction
of avoidance on $AA$ by itself.

\subsection{Two regularity questions}

There are two places to impose regularity, on the input functions
$g_j$ and on the map $f$ that acts on the resulting sum.
We give separate sharp statements for them. Write $M_0=1$ and
\begin{equation}\label{weight}
      \mu_j=M_j/M_{j-1}\ge1,\qquad
      \mu_j\ \text{nondecreasing},\qquad \mu_j\to\infty .
\end{equation}
Use $\E^{\{M\}}$ for the class of smooth functions on open boxes
such that on each compact subbox
\begin{equation}\label{dc}
   |\partial^\alpha g|\le C R^{|\alpha|}M_{|\alpha|}
                  \qquad(\alpha\in\N_0^d)
\end{equation}
for some $C,R>0$ independent of the multi-index. Thus the analytic
weight in this convention is $M_j=j!$. Constants may be different
for different functions.

\begin{thm}[Input threshold]\label{threshold}
If $\sum_{j\ge1}\mu_j^{-1}=\infty$, the positive assertion of
Theorem~\ref{main} and all of Theorem~\ref{mixed} hold with the
input functions in $\E^{\{M\}}$. The realizing maps in the positive
assertion still have \eqref{adm}--\eqref{maps}. The same copy works
for every such weight, with one weight used for each finite list.
If the series converges, for every infinite compact $A$ there is
one $g\in\E^{\{M\}}(\R)$ for which $g(A)$ is avoidable for
$C^{1,1}$ diffeomorphisms.
\end{thm}

For the output we give a criterion on a given compact set for
universality of all its finite linear sums with a prescribed modulus
of the derivative (Theorem~\ref{fixed}). It has two parts. First,
the sets must have bounded depth of sufficiently separated binary
trees. Second, small differences must lie in boundedly many intervals
at the scale of the first-order Taylor error. The second test gives a
local geometric interpretation of the mixed-variable obstruction.

If we also prescribe that $f'$ be constant on the sum, the role of
the series reverses. For an infinite space of finite height,
a copy supporting all linear sums with such changes of variable
in $\E^{\{M\}}$ exists exactly in the convergent case
(Theorem~\ref{output}). For a quasianalytic change of variable, the
constant derivative condition at accumulating points forces
affineness. In \eqref{maps} small variation of the derivative replaces
constancy.

\section[Background and strategy]{Background and strategy}\label{background}

\subsection{Embedding questions on the line}

The similarity question of Erd\H os \cite{Erdos} asks whether a
positive-measure target can exclude every nondegenerate affine
image of a given infinite subset of the line. The surveys of
Svetic \cite{Svetic} and Jung, Lai and Mooroogen \cite{JLM} discuss
the distinctions between positive measure, full measure and category.
The present target quantifier is positive measure throughout.
For countable sets the full-measure version of universality under
translations is automatic, by countable subadditivity. Even a dense
countable subset of an interval has that property, whereas no
homeomorphic image of that dense pattern under an ambient
homeomorphism can lie in a closed nowhere dense set.

Two themes in earlier work are the rate at which a sequence converges
and the number of different patterns visible at some resolution.
For the first see Eigen \cite{Eigen}, Falconer \cite{Falconer},
the exposition of the geometric case by Iosevich and Yavicoli
\cite{IY}, and Jiang and Xi \cite{JX} on sequences with adjacent
ratios bounded below. For the second see Kolountzakis \cite{Kol}
and the toral viewpoint of Mooroogen and Yavicoli \cite{MY}.
The scales in our positive construction decrease faster than every
fixed power of the preceding scale. Their relative sizes are chosen
to absorb the cost of analytic interpolation, even after many
summands have cancelled.

The number of independent summands is itself important.
Bourgain \cite{Bourgain} proved the affine obstruction for three
infinite summands. For two summands see Mora Cuellar, Iosevich,
Kulkarni, Rojas Aravena and Yavicoli \cite{MIKRY} for a geometric
summand, and Ganz \cite{Ganz} for independent dilations without
a spacing assumption. In Section~\ref{grid} we give a finite
form of the reverse ordering of frequencies from \cite{Ganz},
with an explicit tolerance for each entry. We prove it here because
the tolerance is essential for the nonlinear application.
The argument for one affine image of $A+A$ will follow internally.

Burgin, Gao and Yip \cite{BGY} give obstructions for nonconstant
analytic functions on sequences of positive Assouad dimension
and for polynomials of degree at most $d$ applied to $d+2$ infinite
summands. In our positive result the same prescribed narrow frequency
band suffices however many summands occur, but the perturbation
may use arbitrarily many independent parameters. A fixed bound
on polynomial degree would remove that freedom.

Allowing more flexible embeddings leads to a different question.
Feng, Lai and Xiong \cite{FLX} studied bi-Lipschitz universality,
including criteria for sequences. Okechukwu \cite{Oke} constructed
Cantor sets with control of finite linear sums under
$C^1$ changes of variable. That work motivates our use of a tree
with a separate scale at every vertex. In our construction each
source point follows only finitely many right branches, with a
uniform upper bound. This permits the derivative to have a fixed
modulus, and even to arise from a prescribed frequency band.

For perfect sets the distinction between free $C^1$ regularity
and a fixed control of the derivative is decisive. Compare
\cite[Section 6]{Oke}. On the avoidance side see the work on
full-measure targets for Cantor sets by Kolountzakis \cite{KolC}
and Shmerkin and Yavicoli \cite{SY}. Yavicoli \cite{Yav} gives a
full-measure avoidance theorem for nonconstant analytic images of
uncountable analytic sets. Here the second use of the word analytic
is descriptive set theoretic. Our obstruction includes countable
compacta of infinite height, for which a full-measure avoiding
target is impossible. We use the random tree of \cite{Yav} in
the finite version of \cite[Lemmas 6.2--6.3]{Oke}. We recall
its proof and extend its use to maps singular at the point of
infinite height.

For comparisons involving a change in the target condition or the
use of two different Cantor sets, see Gallagher, Lai and Weber
\cite{GLW} on topological universality and Jung and Lai \cite{JL}
on interior of sums with a suitable second Cantor set. Our inputs
are evaluated on independent points of a single chosen thin set.
Theorems~\ref{main} and \ref{mixed} do not assert an affine
universality result for any infinite set.

\subsection{Why analytic interpolation can work}

For intuition, take a convergent sequence of positive numbers
$s_1>s_2>\cdots$ together with zero, and let the sums include
$A-A$. On adjoining $s_{n+1}$ the old value $0$ acquires the nearby
values $\pm s_{n+1}$. If we prescribe independent displacements of
size $\rho_n$ at these three points, a bounded derivative already
requires $\rho_n$ to be of order at most $s_{n+1}$ in the worst
case. The placement argument requires precisely the opposite
inequality.

The solution uses two successive resolutions. At the first resolution
we move all three points by one common displacement. Its allowed
size is much larger than $s_{n+1}$. The target is tested on
much smaller intervals at all three resulting positions. At the
next resolution each of the three points is treated separately,
with correspondingly smaller freedom. The displacement assigned
to an old point is shared by \emph{every} point arriving in its
cluster, however many different formulae represent that old value.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\draw[ink,thick] (0,2.8)--(10.8,2.8);
\draw[ink,thick] (0,0)--(10.8,0);
\foreach \x in {1.2,1.75,2.1,6.6,6.85,7.55,7.8}
  \fill[ink] (\x,2.8) circle (1.5pt);
\foreach \x in {2.8,3.35,3.7,5.95,6.20,6.9,7.15}{
  \fill[pine] (\x,0) circle (1.5pt);
  \draw[pine,thick] (\x-0.09,-0.17)--(\x+0.09,-0.17);
}
\foreach \x in {1.2,1.75,2.1}
 \draw[->,pine] (\x,2.65)--(\x+1.6,0.15);
\foreach \x in {6.6,6.85,7.55,7.8}
 \draw[->,rust] (\x,2.65)--(\x-0.65,0.15);
\node[above] at (1.75,2.9) {$p$};
\node[above] at (7.55,2.9) {$p'$};
\node[right,ink] at (8.2,3.1) {old map};
\node[right,pine] at (8.2,0.25) {new map};
\node[below] at (3.35,-0.28) {three tests};
\node[below] at (6.55,-0.28) {four tests};
\end{tikzpicture}
\caption{Two clusters at one refinement. Arrows within a cluster
have the same horizontal component. The short intervals test target
density after the displacement. Distances are schematic.}
\label{fig:shift}
\end{figure}

There are two costs to control. Interpolation at a cluster of very
close points is usually expensive. Equal data there allow divided
differences of a single smooth function inside the cluster, so the
estimate uses only the separation between clusters. The second cost
comes from the number of points in the target test. A union bound
at every step would lose a constant factor at every refinement.
Instead we keep a more demanding density bound at points that
can produce many further generations. A possible failure at a new
point then forces an excess of missing measure elsewhere. This
excess controls exactly the part of the interval on which the
old point could have been placed.

\subsection{Proof organization}

Sections~\ref{coding}--\ref{levels} construct the source and its
finite approximations. The analytic and quasianalytic cases share
the same construction. Sections~\ref{interpolation} and
\ref{placement} treat interpolation and measure separately.
Section~\ref{trees} proves the negative direction for infinite
height, including critical points of the map. Section~\ref{grid}
treats approximate additive configurations. Section~\ref{mixture}
applies them to functions of several variables.
Sections~\ref{weights}--\ref{flat} treat the opposite sides of the
regularity thresholds and the intrinsic criterion for a fixed set.

\section[Encoding finite height]{Encoding finite height in a perfect set}\label{coding}

\subsection{The compact model}

Use $\N=\{1,2,\ldots\}$, and write $\N_0=\N\cup\{0\}$. Give
$\{0,1\}^{\N}$ its product topology. For $k\in\N_0$ set
\[
 \K_k=\left\{\alpha\in\{0,1\}^{\N}:\sum_{i\ge1}\alpha_i\le k\right\}.
\]
This is closed, since the violation of the bound is witnessed by
a finite prefix. It has a distinguished point $0^\infty$. For
$k\ge1$ its derived set is $\K_{k-1}$. Indeed, after the $k$th
one there is a unique permitted continuation. With fewer ones
we may insert another one arbitrarily far out.

\begin{lem}\label{code}
If $X$ is a compact metric space with $X^{(k)}=\varnothing$,
it is homeomorphic to a closed subspace of $\K_k$.
\end{lem}

\begin{proof}
A discrete subspace of a second-countable space is countable, by
selecting a distinct basic open set isolating each of its members.
Apply this to each of the $k$ layers
$X^{(j)}\setminus X^{(j+1)}$. Hence $X$ is countable. Balls
with radii outside the countable set of distances from the
center form a clopen basis. If $V$ is clopen in $X$ then
\[
                      V^{(j)}=V\cap X^{(j)}
\]
by induction, since neighborhoods may be restricted to $V$.

For a nonempty compact piece of height $h$, the last nonempty
layer is finite by compactness and discreteness. Split the piece
into finitely many clopen pieces each containing exactly one point
of that layer. To make such a partition take pairwise disjoint
clopen neighborhoods of its points and attach the leftover clopen
set to one of them.

We claim that a piece of height $h$ with a single point $x$ in its
last layer embeds in $\K_{h-1}$ with $x$ sent to $0^\infty$.
For $h=1$ this is immediate. Otherwise choose a decreasing clopen
neighborhood basis $(V_j)_{j\ge0}$ at $x$ starting with the whole
piece. Split each nonempty compact annulus $V_j\setminus V_{j+1}$
as above, using its own last layer. Enumerate all resulting pieces
as $Y_i$. Each has height at most $h-1$ and a single last point.
On $Y_i$ use the prefix of $i-1$ zeros followed by one and then
the inductive code in $\K_{h-2}$. These maps are continuous on
clopen pieces. At $x$ the indices escape every finite set, proving
continuity there as well. The code is injective.

Apply this claim after the first finite splitting of $X$ and use
one additional one, in a distinct first-one position for each
piece, to distinguish its components. There are at most $k$ ones.
Compactness gives a closed image and continuity of the inverse.
\end{proof}

The extra digit in the general statement is useful. A space with
several last points need not embed in the model having a unique
last point at the very same height.

\subsection{One scale at a time}

Fix a nonempty perfect $P\subset\R$. Enumerate all finite binary
words, starting with the empty word, so that parents precede
children. Index the words by $n=1,2,\ldots$ and call the word at
index $n$ the vertex $v_n$. A split at $n$ means the replacement of
$v_n$ by its two children. Begin with any $x_\varnothing\in P$.
If the point $x_{v_n}$ is defined, let
\[
 x_{v_n0}=x_{v_n},\qquad x_{v_n1}=x_{v_n}+\epsilon_n s_n\in P,
 \qquad \epsilon_n\in\{-1,1\},\ s_n>0.
\]
The sign is allowed to depend on the point. It is enough to choose
the distance from the available distances in $P$. Define
\begin{equation}\label{scales}
 L_n=2^{n^2},\qquad \rho_n=s_n^{L_n},\qquad
 s_1<1/8,\qquad s_{n+1}<2^{-3n-8}\rho_n^2.
\end{equation}
The last inequality is imposed as we choose $s_{n+1}$. Existence
follows from the absence of isolated points. In particular
\begin{equation}\label{rates}
 \sum_{j>n}s_j\le 2s_{n+1},\qquad
 s_{n+1}=o(s_n^D)\quad\text{for every fixed }D>0.
\end{equation}

For an infinite path $\alpha$ let $\pi(\alpha)$ be the limit
of the points at its vertices. It is the initial point plus the
sum of the signed increments at all its right turns. It lies in
$P$ by closedness. Continuity follows from the uniform tail bound.
Two paths whose first distinct turns occur at vertex $v_n$ have
images separated by at least $s_n-2\sum_{j>n}s_j>s_n/2$.
Consequently $\pi$ is a homeomorphism onto its image.

For any $X$ in Lemma~\ref{code} choose a closed copy
$Y\subseteq\K_k$ and put
\[
                           A=\pi(Y).
\]
Only the map $\pi$ and the bound on the number of right turns will
matter. In particular this construction gives a nested family of
compact sets $\pi(\K_k)$ inside $P$ for all $k$ at once.

\begin{rem}\label{dimension}
The whole path set $\pi(\{0,1\}^{\N})$ has Hausdorff dimension zero.
After $n$ splits there are $n+1$ remaining cylinders. The diameter
of each is at most $4s_{n+1}$. The sum of their diameters raised
to any fixed positive power tends to zero. This fact alone does
not explain the embedding theorem. The whole path set is perfect
and is excluded by the converse.
\end{rem}

\subsection{Truncation without changing the domains}

Fix a finite list of sums \eqref{sum} on $A$. Call its union $S$.
Suppose also that the finite exterior set $Z$ from the main theorem
has been fixed. We need to truncate paths by taking only left
turns from some point on. Such truncation need not preserve $Y$.
We make a preliminary enlargement that preserves both the analytic
domains and the exterior conditions.

After $N$ splits retain the frontier cylinders meeting $Y$ and
intersect their union with $\K_k$. Call this compact set $Y_N^*$.
These sets decrease to $Y$. Indeed, the maximum diameter of a
frontier cylinder in the path metric tends to zero, since every
fixed finite level is eventually processed. Every prefix allowed
by $Y_N^*$ after the cut can continue forever to the left.

For all large $N$, $A_N^*=\pi(Y_N^*)$ lies in a fixed compact
interval inside the intersection of the domains. This follows from
nested compactness and the interval hypothesis. Similarly, the
compact unions of sums on these enlargements decrease to $S$.
For the latter assertion a point in all the unions admits, along
a subsequence, a representation with fixed summand labels and
converging inputs. The limits belong to $A$. It follows that a
single cut can be chosen so that the resulting enlarged union
$S_*$ misses $Z$ by a positive distance if $Z$ is nonempty. We
fix this cut, suppress $N$ and write $Y_*,A_*$ for the enlarged
sets. In particular there is no assumption about the analytic
functions at path values far outside their stated domains.

\section[Separation of sums]{Separation after cancellation}\label{levels}

\subsection{Uniqueness of jets}

For the next two sections the inputs may be analytic, or may satisfy
\eqref{dc} for a common weight with
\begin{equation}\label{div}
                      \sum_{j=1}^{\infty}1/\mu_j=\infty.
\end{equation}
We record precisely which parts of the Denjoy--Carleman theorem
are used. In one variable the theorem
\cite[Theorem 3.6]{Rainer} implies that a function satisfying
\eqref{dc} and flat at an interior point is identically zero on
its interval. Each shifted weight
\[
                        M^{[r]}_j=M_{j+r}/M_r
\]
satisfies \eqref{weight} and \eqref{div}, since its quotients are
$\mu_{r+j}$. Thus the same uniqueness holds for all fixed-order
derivatives, with the shifted estimates when needed. We never
require the original class to be closed under differentiation.

Precomposition with an affine map preserves the estimates on compact
subboxes whose images stay in the original domain. Indeed the
order-$j$ chain rule has constant coefficients bounded in total by
the $j$th power of a constant depending on the linear map. This
also proves uniqueness from a zero jet in a small box by restriction
to straight lines through the center. Such a restriction has
zero derivatives of every order when all partial derivatives
vanish there. Finally, a one-variable function with zeros
accumulating at an interior point has zero jet there by repeated
Rolle, and hence vanishes identically.

We distinguish a nonzero germ from a function with nonzero value at
the center. The following use of quasianalyticity allows the leading
coefficient to vanish at the center.

\begin{lem}[Ordered small arguments]\label{germ}
Suppose $G$ has a nonzero germ at $0\in\R^h$ and satisfies the
above estimates in a neighborhood, allowing a fixed shift of $M$.
For each $l$, let
\[
 x_i(l)=s_{n_i(l)},\qquad n_1(l)<\cdots<n_h(l),\qquad
 n_1(l)\longrightarrow\infty .
\]
There exists $D>0$ such that
$|G(x_1(l),\ldots,x_h(l))|\ge x_h(l)^D$ for all sufficiently
large $l$.
\end{lem}

\begin{proof}
For $h=1$ there is a first nonzero Taylor coefficient and the
assertion follows by increasing the exponent by one. For $h>1$
write $x'=(x_1,\ldots,x_{h-1})$. Let $j$ be the least index for
which
\[
               H(x')=\frac1{j!}\partial_h^jG(x',0)
\]
is a nonzero germ. Such an index exists, since otherwise all mixed
partial derivatives at zero vanish. The finitely many lower
coefficients vanish on one common neighborhood. Taylor's formula
in the last variable with a bounded remainder gives
\[
                 G(x',x_h)=x_h^j\big(H(x')+O(x_h)\big)
\]
uniformly there. The coefficient $H$ satisfies a shifted estimate.
Inductively $|H(x')|\ge x_{h-1}^{D'}$ eventually on the chosen
tuples. Since $x_h=o(x_{h-1}^{D'})$ by \eqref{rates}, the error
is at most half this bound. We obtain a lower bound
$x_h^{j+D'+1}$ on increasing $l$.
\end{proof}

\subsection{The finite sets}

After the preliminary cut, let $P_n$ consist of the sum values
from the entire list with paths in $Y_*$ truncated just after the
first $n$ splits. Thus we follow left turns at every subsequent
vertex. Let $b_0$ be the largest number of summands in any member
of the list and $b_1$ the number of sums in it. Put $H=kb_0$.
There are only $n+1$ frontier vertices, whence
\begin{equation}\label{size}
             |P_n|\le b_1(n+1)^{b_0}.
\end{equation}
Here and below $|P_n|$ for a finite set of nodes denotes cardinality.
We have $P_n\subseteq P_{n+1}$, and
\begin{equation}\label{exhaust}
                       \bigcup_n P_n=S_*.
\end{equation}
Indeed every path used has finitely many right turns, and is its
own truncation at all sufficiently late stages. Only finitely
many paths are used for any one representation.

\begin{lem}[Separation]\label{sep}
There are $C>0$ and $n_1$ such that for $n\ge n_1$,
\[
                p,p'\in P_n,\quad p\ne p'
           \quad\Longrightarrow\quad |p-p'|\ge s_n^C .
\]
\end{lem}
\begin{proof}
Any difference is a sum of at most $2b_0$ signed input values
with arguments of the form
\[
             x_\varnothing+\sum_{i\in I}\epsilon_i s_i,
             \qquad |I|\le k,\quad I\subseteq\{1,\ldots,n\}.
\]
At most $2H$ different indices occur. List them in increasing
order and record the signs, the arguments in which each occurs,
and the labels of the functions. There are finitely many such
patterns. For each pattern the difference is a function of the
listed scales obtained by affine substitutions and addition.

If the assertion fails, choose nonzero differences smaller than
$s_{n(l)}^l$ in absolute value with $n(l)\to\infty$. On passing
to a subsequence the pattern is fixed. For each index separately,
thin the sequence to make that index fixed or tending to infinity.
The latter indices form a final segment. Substitute the frozen
scales. If no variable remains, the difference is a nonzero
constant and we are done. Otherwise we obtain a germ $G$ in the
remaining variables at zero. All arguments in the limit belong to
the compact interval fixed in Section~\ref{coding}, so the germ
is defined and satisfies \eqref{dc}. It cannot be the zero germ,
since the chosen differences are nonzero arbitrarily close to
zero in the parameter space. Lemma~\ref{germ} now bounds them
below by a fixed power of the last remaining scale, which is at
least $s_{n(l)}$. This contradicts the choice of the sequence.
\end{proof}

\subsection{Parents and the number of remaining turns}

For $p\in P_n$, define $h_n(p)$ to be the largest value of
\[
 H-\text{number of right turns used in a representation of }p
\]
with multiplicities among the summands. We include all
representations at level $n$ in this maximum, even those from
different sums. It is an integer between zero and $H$.

\begin{prop}\label{parents}
For all sufficiently large $n$, $P_{n+1}$ is partitioned into
sets $C_n(p)$ indexed by $p\in P_n$. For constants $C_0$ and $B$
independent of $n$,
\begin{align}
 p&\in C_n(p),&
 |C_n(p)|&\le B,&
 |x-p|&\le C_0s_{n+1}\quad(x\in C_n(p)),\label{clusters}\\
 h_{n+1}(p)&=h_n(p),&
 h_{n+1}(x)&\le h_n(p)-1&&\quad(x\in C_n(p)\setminus\{p\}).
 \label{turns}
\end{align}
\end{prop}
\begin{proof}
Drop the last increment in a representation at level $n+1$.
The resulting level-$n$ value is within $C_0s_{n+1}$ of it by the
mean value theorem and bounded derivatives on the fixed compact
interval. By Lemma~\ref{sep} and \eqref{rates} this parent value is
unique, even if the representation is not. Its fiber is $C_n(p)$.

For a fixed sum, each summand changes by zero or by the difference
of its values at the two children of the unique vertex just split.
This gives at most $2^{b_0}$ increments for that sum, across
\emph{all} representations. We may take $B=b_1 2^{b_0}$.

All old representations have an unchanged extension by left turns.
Every new representation of an old value drops to the same value
on removing its last increments and uses at least as many right
turns as that earlier representation. This gives equality in the
first part of \eqref{turns}. A distinct child requires at least one
new right turn in every representation, proving the inequality.
\end{proof}

\begin{ex}
For a difference of two equal inputs at the new vertex the two
right increments can cancel. Then the representation spends two
turns without changing its value. This does not lower the maximum
defining $h_{n+1}$, because the earlier representation also extends
without either turn. Using one arbitrary representation at every
level could lose the persistence in \eqref{turns}.
\end{ex}

\section[Interpolation]{Interpolation with a prescribed frequency band}
\label{interpolation}

We now solve the finite analytic problem that will be used at
each step. The interpolation data can change with the target.
Uniformity in all admissible values will be important in choosing
a single starting stage before fixing the size of the final copy.

\begin{prop}[Cluster interpolation]\label{interp}
Fix the sets $P_n$, clusters $C_n(p)$, exterior jet data $(Z,m)$
and frequency interval $J$ above. There are a compact
$K\subset J\cup(-J)$ and an integer $n_2$ such that the following
holds for every $n\ge n_2$. For arbitrary real numbers
\[
                   |v_p|\le\rho_n,\qquad p\in P_n,
\]
there is a smooth $b_n$ supported in $K$, with Hermitian symmetry
$b_n(-t)=\overline{b_n(t)}$, such that $V_n=\mathcal I b_n$ has
\begin{align}
 V_n(x)&=v_p &&(p\in P_n,\ x\in C_n(p)),\label{clusterdata}\\
 V_n^{(i)}(z)&=0 &&(z\in Z,\ 0\le i\le m),\label{jetzero}\\
 \max_{0\le j\le n}\|b_n^{(j)}\|_\infty&\le 2^{-n}.\label{bn}
\end{align}
\end{prop}

There is no lower bound on the spacing of nodes in a single cluster
in the cost of this proposition. The number of nodes and the
separation at the \emph{preceding} level suffice. A polynomial
interpolant at all the nodes is possible by the usual Newton
formula \cite{deBoor}. The main question is what its coefficients
cost after conversion into a function with small Fourier density.

\subsection{A smooth window}

We first construct a compactly supported smooth probability density
whose derivative growth is sufficiently controlled. The elementary
convolution argument is also useful with general weights below.
For related constructions see \cite[Section 3]{Rainer}.

\begin{lem}\label{window}
Let $I$ be a bounded closed interval. For arbitrarily small $a>0$
there is a nonnegative, even, smooth probability density $\phi$
supported in $[-a,a]$ with
\begin{equation}\label{gev2}
           \|\phi^{(j)}\|_\infty\le D^{j+1}((j+1)!)^2
                        \qquad(j\ge0)
\end{equation}
for some $D\ge1$, such that $\Phi=\mathcal I\phi$ satisfies
$\Phi(x)>1/2$ on $I$.
\end{lem}
\begin{proof}
Choose $a$ so small that $\cos(tx)>1/2$ for $|t|\le a$ and $x\in I$.
Let $c>0$ be chosen so $\sum_{j\ge1} c/j^2<2a$. Take independent
uniform variables on the centered intervals of lengths
$\ell_j=c/j^2$. Their sum converges absolutely and its law is a
symmetric probability on $[-a,a]$.

To bound the $j$th derivative, first form the density of the
tail starting at $j+1$. This is bounded by $1/\ell_{j+1}$ by the
first interval average. It is continuous, since convolution of two
interval densities is continuous, and convolution with the remaining
probability preserves continuity. Write a centered interval average
of length $\ell$ of a continuous function $h$ as
\[
             A_\ell h(t)=\ell^{-1}\int_{t-\ell/2}^{t+\ell/2}
                                    h(v)\dd v .
\]
Its derivative is
$\ell^{-1}(h(t+\ell/2)-h(t-\ell/2))$. Apply the first $j$
averages to the tail density. Their derivatives can be taken one
at a time, since translations and averages commute. This proves
existence of continuous derivatives through order $j$ with bound
\[
              \frac{2^j}{\ell_1\cdots\ell_j\ell_{j+1}}
               =2^j c^{-j-1}((j+1)!)^2.
\]
These continuous densities of the fixed law agree for different $j$
by almost everywhere equality and continuity. The estimate holds
at every order. Evenness and the choice of $a$ give the asserted
lower bound.
\end{proof}

\subsection{Controlling the Newton coefficients}

Here is the precise estimate that avoids a dependence on the
smallest of the new spacings. For a real polynomial $P$ write
$\|P\|_{\mathrm{coef}}$ for the sum of the absolute values of
its monomial coefficients. This norm is submultiplicative by
the convolution formula for coefficients.

\begin{lem}\label{newton}
Let $M$ distinct real nodes in $[-R,R]$, $R\ge1$, be partitioned
into consecutive groups. Suppose that the distance between nodes
in different groups is at least $\gamma$, where $0<\gamma\le1$.
For each group $G$ let $h_G$ be a smooth real function on its
convex hull with
\[
             |h_G^{(j)}(x)|/j!\le v D^{j+1}
             \qquad(0\le j<M)
\]
there, for fixed $D\ge1$ and $v\ge0$. It is enough to give the
value for a singleton. The polynomial of degree at most $M-1$
interpolating the indicated values has
\[
             \|P\|_{\mathrm{coef}}
                    \le v(C/\gamma)^M
\]
with $C$ depending only on $R,D$.
\end{lem}

\begin{proof}
Number the nodes $x_1<\cdots<x_M$. Write $d_{i,j}$ for the
divided difference of order $j$ on the consecutive nodes starting
at $x_i$. For a list in one group the coefficient of $x^j$
in its degree-$j$ interpolant is this divided difference.
Subtract the interpolant from $h_G$ and apply Rolle's theorem
$j$ times to obtain
\[
                         |d_{i,j}|\le vD^{j+1}.
\]
For a mixed list use the recursion
\[
 d_{i,j}=\frac{d_{i+1,j-1}-d_{i,j-1}}{x_{i+j}-x_i}.
\]
Its denominator is at least $\gamma$ because the groups are
consecutive. Induction gives
\[
                   |d_{i,j}|\le vD(D+2/\gamma)^j.
\]
The Newton formula is
\[
             P(x)=\sum_{j=0}^{M-1}d_{1,j}\prod_{i=1}^j(x-x_i).
\]
Each product has coefficient norm at most $(1+R)^j$.
The asserted estimate follows by summing the geometric bound.
\end{proof}

\begin{rem}
On two very close nodes, independent prescribed values of opposite
sign give a first divided difference proportional to the reciprocal
of their separation. In our application the prescribed values for
the polynomial will differ even within a cluster, because we divide
by a window and impose extra zeros. What survives is the stronger
property used above. All data on one cluster are evaluations of a
function with uniform derivative estimates proportional to $v$.
\end{rem}

\subsection{Modulation and exterior zeros}

\begin{proof}[Proof of Proposition~\ref{interp}]
Choose a compact interval $I$ containing $S_*$ in its interior.
Write
\[
                  Q(x)=\prod_{z\in Z}(x-z)^{m+1}
\]
with the empty product equal to one. Take $\tau\in J$ and $a>0$
as in Lemma~\ref{window} so small that
$[\tau-a,\tau+a]\subset J$. Use the window there and set
\[
           K=[\tau-a,\tau+a]\cup[-\tau-a,-\tau+a].
\]
On a neighborhood of $S_*$ in the complex plane consider the two
functions
\begin{equation}\label{twoH}
 H_1(z)=\frac{\cos(\tau z)}{Q(z)\Phi(z)},\qquad
 H_2(z)=\frac{\sin(\tau z)}{Q(z)\Phi(z)} .
\end{equation}
They are holomorphic there by compactness, the exclusion of $Z$
and the lower bound for $\Phi$. In particular on some fixed real
neighborhood of $S_*$ their derivatives divided by $j!$ are bounded
by $D_1^{j+1}$, by the Cauchy estimates on discs of one fixed radius.
This step does not require $Q$ to be nonzero on the full convex
hull of $S_*$.

For large $n$ the hull of every $C_n(p)$ is contained in this real
neighborhood, by \eqref{clusters}. The groups are consecutive,
and different groups are at distance at least $s_n^C/2$ by
Lemma~\ref{sep}. Apply Lemma~\ref{newton} twice to $P_{n+1}$,
using in group $C_n(p)$ the functions $v_pH_1$ and $v_pH_2$.
With $M=|P_{n+1}|$ write $P^{(1)},P^{(2)}$ for the resulting
polynomials. They have degree $<M$ and
\begin{equation}\label{coeff}
              \|P^{(i)}\|_{\mathrm{coef}}
                   \le\rho_n(D_2s_n^{-C})^M .
\end{equation}
Define
\[
 V_n(z)=Q(z)\Phi(z)
        \left(P^{(1)}(z)\cos(\tau z)+P^{(2)}(z)\sin(\tau z)\right).
\]
Equation~\eqref{clusterdata} follows from the identity
$\cos^2+\sin^2=1$, including points where one carrier vanishes.
The factor $Q$ gives \eqref{jetzero}.

For a polynomial $R$ we have the integration by parts identity
\begin{equation}\label{ibp}
 R(z)\Phi(z)=\mathcal I\big(R(i\,d/dt)\phi\big)(z).
\end{equation}
Indeed $i\int e^{itz}\phi'(t)\dd t=z\Phi(z)$ and all boundary
terms vanish. Multiplication by $e^{\pm i\tau z}$ translates the
density by $\pm\tau$. Apply these two rules to $V_n$ with
$R=QP^{(i)}$ and expand the sine and cosine. The resulting $b_n$
has support in $K$. It is Hermitian since the initial density is
real even, multiplication by $i\,d/dt$ preserves the symmetry,
and the coefficients of the opposite translations are complex
conjugates.

Write $d_0=\deg Q$, $W=M+n+d_0+1$. For $j\le n$, the triangle
inequality, \eqref{gev2} and \eqref{coeff} give
\begin{equation}\label{crude}
 \|b_n^{(j)}\|_\infty\le
      2\|Q\|_{\mathrm{coef}}\,\rho_n(D_2 s_n^{-C})^M
                                    D^W(W!)^2 .
\end{equation}
In particular none of the constants depends on the choices $v_p$.
Let $t_n=\log(1/s_n)>\log 8$. The logarithm of the right side
is bounded above by
\[
   -(L_n-CM)t_n + C_3 W\log(2W).
\]
The integer $W$ is bounded by a fixed polynomial in $n$ by
\eqref{size}, whereas $L_n=2^{n^2}$. For all sufficiently large
$n$ we have $CM<L_n/2$ and
\[
                C_3 W\log(2W)+n\log 2<(L_n/2)\log 8 .
\]
This proves \eqref{bn}.
\end{proof}

\subsection{The spectral estimate and the limit map}

The following consequences will be used when the displacements
depend on earlier choices. If we start at $n_0\ge n_2$, then for
\emph{any} successive choices in Proposition~\ref{interp} the series
$\sum_{n\ge n_0}b_n$ converges in $C^\infty$ to a smooth function
supported in $K$. Indeed at each order $j$ there are at most
finitely many terms before the estimate \eqref{bn} applies.
For a partial sum or the complete sum we have
\[
             \left\|\sum b_n\right\|_1
                 \le |K|\sum_{n\ge n_0}2^{-n}.
\]
Taking $n_0$ large enough makes this less than
$\min(\eps,1/(2\sigma))$ with $\sigma=\sup J$. Thus not only the
final function but every partial sum gives an admissible perturbation.
In particular the derivative of $x+\sum V_n(x)$ is between $1/2$
and $3/2$ on the entire line at every step.

We also obtain the jet conditions in the limit, either by uniform
convergence on compact subsets of $\C$ or by differentiating under
the integral. The common compact set $K$ lies strictly inside
$\Omega$, even for the infinite sum. A bound on support by the
closure of $\Omega$ alone would not give the support condition
in \eqref{adm}.

\begin{cor}\label{schwartz}
In Theorem~\ref{main}(3) the perturbation can in addition be chosen
in any prescribed neighborhood of zero in the Schwartz space on
$\R$.
\end{cor}
\begin{proof}
Once the placement argument below has been established, increase
$n_0$ to handle the finitely many seminorms defining a smaller
basic neighborhood. For any nonnegative integers $r,j$ we have
\[
 \sup_{x\in\R}|x^rV_n^{(j)}(x)|
 \le\int_K\left|\frac{d^r}{dt^r}\big((it)^j b_n(t)\big)\right|\dd t
 \le C_{r,j,K}2^{-n}
\]
for $n\ge r$. This follows by integration by parts. The sum of
these bounds tends to zero as $n_0$ tends to infinity. The placement
works for every sufficiently late start.
\end{proof}

\section[Placement in a dense interval]{Placement in a dense interval}\label{placement}

The interpolation argument specifies displacements without any
reference to the target. We now make choices that allow every
point of $S_*$ to reach the target. It is essential that the
condition at an old point can be maintained at every later step
without a fixed multiplicative loss.

\subsection{An inequality for translated tests}

\begin{lem}\label{mass}
Let $I$ be an interval of length $\ell>0$, $D\colon\R\to[0,1]$
measurable, $0<d<d'<1$, and $e_1,\ldots,e_r\in\R$ with
$1\le r\le B$. Suppose that $d'-d\ge Bd$. Set
$b=2\max_i|e_i|$. If
\begin{equation}\label{excess}
                       \int_I(D-d)<-b ,
\end{equation}
there is a $y\in I$ such that
\[
           D(y)\le d,\qquad D(y+e_i)\le d'\quad(1\le i\le r).
\]
\end{lem}
\begin{proof}
Let $U=\{y\in I:D(y)\le d\}$ and
$V=\{y\in I:D(y)>d'\}$. If the conclusion fails, every point of
$U$ outside the two endpoint strips of total length at most $b$
lies in one of $V-e_i$. Hence $|U|\le b+B|V|$. The negative
part of $D-d$ is bounded by $d$ on $U$ and is zero outside $U$,
whereas the positive part is at least $d'-d$ on $V$. Consequently
\[
 \int_I(D-d)\ge(d'-d)|V|-d|U|
       \ge(d'-d-Bd)|V|-db\ge-b .
\]
This contradicts \eqref{excess}.
\end{proof}

The lemma does not require a uniform positive fraction of positions
where the first test succeeds. It uses the fact that a failure at
a shifted position has to exceed a \emph{larger} threshold. The
cost of translating a successful center past an endpoint is the
only error term.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\fill[pine!15] (0,0) rectangle (0.55,2.5);
\fill[pine!15] (9.65,0) rectangle (10.2,2.5);
\draw[ink,->] (0,0)--(10.6,0);
\draw[ink,->] (0,0)--(0,2.8) node[above] {$D$};
\draw[ink,densely dashed] (0,0.85) node[left] {$d$}--(10.2,0.85);
\draw[ink,densely dashed] (0,2) node[left] {$d'$}--(10.2,2);
\fill[pine!40] (1.25,0.85)--(1.6,0.35)--(2.1,0.5)--(2.45,0.85)--cycle;
\fill[rust!35] (6.9,0.85)--(6.9,2.28)--(7.65,2.5)--(7.65,0.85)--cycle;
\draw[ink,thick] (0,1.25)--(1.25,0.85)--(1.6,0.35)--(2.1,0.5)--(2.45,0.85)--(3,1.5)--(4,1.2)--(5.6,1.5)--(6.9,2.28)--(7.65,2.5)--(8.6,1.4)--(9.4,1.3)--(10.2,1.7);
\node[pine] at (1.85,-0.28) {$U$};
\node[rust] at (7.35,-0.28) {$V$};
\node[above,pine] at (2.2,2.08) {deficit at $U$};
\node[below,rust] at (5.35,0.77) {excess on $V$};
\end{tikzpicture}
\caption{The two thresholds in Lemma~\ref{mass}. Only a portion
of the positive excess is shown. A failed family of translated
tests would force enough of this excess to contradict the mean.}
\label{fig:threshold}
\end{figure}

\subsection{Maintaining the density bounds}

Let $E$ now be a compact set of positive measure contained in the
original target. For $0\le h\le H$ define
\[
       \delta_h=\frac1{8(8B+8)^h},\qquad
       d_h(n)=\delta_h(1-2^{-n}).
\]
Here $H$ is the maximum number of turns, and $B$ the uniform bound
in Proposition~\ref{parents}. Larger values of $h$ give smaller
thresholds. The difference for a fixed $h$ is
\begin{equation}\label{increment}
              d_h(n+1)-d_h(n)=\delta_h2^{-n-1}.
\end{equation}
Choose $n_0$ large enough for all previous estimates and so that
for every $n\ge n_0$,
\begin{equation}\label{slack}
     \frac{\rho_{n+1}}{\rho_n}
          +2C_0\frac{s_{n+1}}{\rho_n}<\delta_H 2^{-n-1}.
\end{equation}
This is possible because $\rho_{n+1}\le s_{n+1}$ and
$s_{n+1}/\rho_n<2^{-3n-8}\rho_n$.

We construct partial maps
\[
      f_n(x)=a+\lambda\left(x+\sum_{j=n_0}^{n-1} V_j(x)\right).
\]
The inductive requirement at $p\in P_n$ is that
\begin{equation}\label{ind}
 \frac{|[f_n(p)-\lambda\rho_n,f_n(p)+\lambda\rho_n]\setminus E|}
           {2\lambda\rho_n}\le d_{h_n(p)}(n).
\end{equation}
Take $a$ to be a Lebesgue density point of $E$ and $R>1$ with
$S_*\subset[-R,R]$. At the initial stage every interval in
\eqref{ind} lies in $[a-(R+1)\lambda,a+(R+1)\lambda]$. Its missing
measure is at most $o(\lambda)$ as $\lambda\downarrow0$. Since
$\rho_{n_0}>0$ is now fixed, the ratios in \eqref{ind} tend
uniformly to zero. Fix a sufficiently small $\lambda>0$. This is
the only use of a density point and requires no prescribed rate
in the density theorem.

Suppose \eqref{ind} holds. Fix one $p\in P_n$, let $h=h_n(p)$ and
write $I$ for its current interval of length $\ell=2\lambda\rho_n$.
For $r=\lambda\rho_{n+1}$ define
\[
                 D(y)=\frac{|[y-r,y+r]\setminus E|}{2r}.
\]
Integration in the opposite order gives
\begin{align}
 \int_I D(y)\dd y
 &=\int_{\R\setminus E}\frac{|I\cap[z-r,z+r]|}{2r}\dd z
 \notag\\
 &\le |I\setminus E|+2r
 \le \ell\left(d_h(n)+\frac{\rho_{n+1}}{\rho_n}\right).
 \label{volume}
\end{align}
The $2r$ accounts for all points outside $I$ within distance $r$
of $I$.

Set $d=d_h(n+1)$. If $C_n(p)=\{p\}$, \eqref{volume},
\eqref{increment} and \eqref{slack} imply that some $y_p\in I$
satisfies $D(y_p)\le d$. This includes every case with $h=0$.
Otherwise set $d'=d_{h-1}(n+1)$, well defined by \eqref{turns}.
We have $d'-d\ge Bd$. Use the shifts
\[
                   e_x=f_n(x)-f_n(p),
                  \qquad x\in C_n(p)\setminus\{p\}.
\]
The derivative bound after Proposition~\ref{interp} gives
$|e_x|\le 2\lambda C_0s_{n+1}$. Consequently
\[
             \frac{2\max_x|e_x|}{\ell}
                         \le2C_0\frac{s_{n+1}}{\rho_n}.
\]
Equations \eqref{volume}, \eqref{increment} and \eqref{slack} yield
\eqref{excess}. By Lemma~\ref{mass} we obtain $y_p\in I$ with
\[
           D(y_p)\le d,\qquad D(y_p+e_x)\le d'
                 \quad(x\in C_n(p)\setminus\{p\}).
\]

Set $v_p=(y_p-f_n(p))/\lambda$ for each parent. These numbers
satisfy $|v_p|\le\rho_n$. Proposition~\ref{interp} realizes them
simultaneously. Then $f_{n+1}(p)=y_p$ and
$f_{n+1}(x)=y_p+e_x$ for every other member of its cluster.
Since $h_{n+1}(x)\le h-1$, its permitted threshold is at least
$d'$. For the old point the threshold is exactly $d$.
This proves \eqref{ind} at the next stage.

\subsection{Conclusion and a simultaneous extension}

The limiting map $f$ has \eqref{adm} and \eqref{maps}, with the
required jets. If $x\in S_*$ then $x\in P_n$ for every sufficiently
large $n$ by \eqref{exhaust}. The threshold in \eqref{ind} is less
than one, so $\dist(f_n(x),E)\le\lambda\rho_n$. Letting $n$ tend
to infinity and using closedness gives $f(x)\in E$.
This proves Theorem~\ref{main}$(2)\Rightarrow(3)$ and the positive
placement statement of Theorem~\ref{threshold}. The implication
$(3)\Rightarrow(1)$ in Theorem~\ref{main} follows by using the
identity as the sole input.

\begin{cor}[Several prescribed perfect sets]\label{several}
Let $(P_i)_{i\ge1}$ be nonempty perfect sets in the line and let
$(X_i)_{i\ge1}$ be nonempty compact metric spaces, each of finite
height. Copies $A_i\subset P_i$ can be chosen so that the entire
positive statement holds for any finite list of sums of the form
\[
                     \sum_{j=1}^{b}g_j(A_{i_j}).
\]
The indices may repeat. For the quasianalytic version of the
statement use a common admissible weight satisfying \eqref{div}.
\end{cor}
\begin{proof}
Use countably many binary trees with their roots in the respective
perfect sets. Give all vertices a single enumeration with parents
before children, for example in order of tree index plus depth,
breaking ties arbitrarily. There are finitely many vertices at any
fixed value of that integer. Impose \eqref{scales} in this one
enumeration, allowing each sign to depend on the tree and point.

Once a list of sums is fixed, only finitely many trees occur.
Take the preliminary cut in each of these, using the domains of
the corresponding unary inputs. The set of signed differences
still uses finitely many expressions, now with possibly different
constant terms inside the unary functions. The separation proof
is unchanged because these constants are frozen in each pattern.
Take $H$ to be the maximum of the sums of the height bounds in
a single expression. At each step at most one vertex in all the
relevant trees splits. Thus the increment bound, the parent
uniqueness and \eqref{turns} hold also at steps with no change.
There are still at most $n+1$ frontier vertices per tree and
\eqref{size} holds. All subsequent estimates use only these
properties and the compact enlarged union, so the conclusion
follows.
\end{proof}

\begin{rem}
The simultaneous assertion is finite even if the family of copies
is countable. For instance, the countable family of constant
functions taking all rational values in $[0,1]$ cannot have their
images placed together in a closed nowhere dense target under any
homeomorphism. Thus no analogous assertion with all countable
lists is possible in this formulation.
\end{rem}

\section[Separated trees]{Separated trees and critical points}\label{trees}

We next prove the obstruction giving the necessity of finite height.
The argument requires no rate of separation between successive
generations, only sufficient separation between siblings. We give
details of the finite probability estimate so that the uniformity
in the derivative is explicit.

\subsection{A finite probability estimate}

Take $\T=\R/\Z$ with its usual circle metric, normalized to have
circumference one. A closed subinterval of $[0,1]$ will also denote
its image in $\T$. At each internal vertex of a full binary tree of
depth $n$ place an independent uniform random mark $R_v\in\T$.
Fix $J_0=[1/2,3/4]$. At a parameter $t\in J_0$, allow a left
turn at a mark in $[0,1-t]$ and a right turn at a mark in $[0,t]$.
A path to depth $n$ must use one common value of $t$ for all its
turns. For $\delta>0$ the enlarged tests use the closed
$\delta$-neighborhoods of these arcs.

\begin{lem}[Yavicoli and Okechukwu]\label{prob}
For every $\gamma>0$ there exist $n$ and $\delta>0$ for which the
probability that any path to depth $n$ passes the enlarged tests
for some $t\in J_0$ is less than $\gamma$.
\end{lem}

\begin{proof}
We include the qualitative argument of \cite[Lemma 6.2]{Oke}
for the estimate from \cite[Lemma 2.1]{Yav}. For $I=[a,b]\subseteq
J_0$ let $q_n(I)$ denote the probability of success with the exact
tests and parameter in $I$. Put $q_n(\varnothing)=0$. For a fixed
path the joint constraint set on marks and parameter is compact.
Its projection onto the marks is compact, and finitely many paths
suffice. This proves measurability also for enlarged tests.
By truncating paths the probabilities decrease to limits $q(I)$.

Represent the root mark by $r\in[0,1)$. In the two subtrees the
available parameters are respectively
\[
 I_L=I\cap(-\infty,1-r],\qquad I_R=I\cap[r,\infty).
\]
Given $r$, the events of success in the two subtrees are independent
because their marks are independent. The successful parameters
in the two events can differ, since the event at the root requires
just one successful path. Therefore
\[
 q_{n+1}(I)=\int_0^1\big(q_n(I_L)+q_n(I_R)
                              -q_n(I_L)q_n(I_R)\big)\dd r .
\]
For $r\le1/4$, both $I_L$ and $I_R$ are all of $I$.
Writing $w=b-a$, the integral of the first two terms is
\[
         (1-w)q_n(I)+
         \int_a^b\big(q_n([a,s])+q_n([s,b])\big)\dd s .
\]
Indeed, the left interval is full up to $r=1-b$, then shrinks
until $r=1-a$. The right interval is full up to $r=a$ and
then shrinks until $r=b$. Bounded convergence gives
\begin{equation}\label{probineq}
 w q(I)+q(I)^2/4
   \le \int_a^b\big(q([a,s])+q([s,b])\big)\dd s .
\end{equation}
The right side is at most $2wq(I)$, so $q(I)\le4w$, including
the case $w=0$. Now let $D$ be the supremum of $q(I)/w$ over
intervals of positive length. It is finite. The lengths of the
two subintervals in the integrand add to $w$, so the same right
side is at most $Dw^2$. Divide \eqref{probineq} by $w^2$ and
take a sequence tending to the supremum. We obtain
$D+D^2/4\le D$. Thus $D=0$ and $q(J_0)=0$.

Choose a finite $n$ with $q_n(J_0)<\gamma$. For this $n$ the
enlarged events decrease to the exact event as the tolerance
decreases to zero. To see the equality of the intersection, pass
to a constant path and a convergent subsequence of parameters.
Continuity of the closed arc tests yields the result.
\end{proof}

\subsection{Geometry of the tree}

\begin{defn}
Let $0<\eta<1/4$. A separated tree of depth zero in $S$ is a
point of $S$. A separated tree of depth $n+1$ with parameter
$\eta$ consists of two such trees of depth $n$ with marked leaves
$a<b$, one in each. The two leaf sets must each have diameter at
most $\eta(b-a)$. Assign the tree with leaf $a$ to the left.
We call $S$ bounded in branching if for some $\eta$ and some
$n$ no such depth-$n$ tree occurs in $S$.
\end{defn}

At a vertex let $d_v=b_v-a_v$ denote the distance between its two
marked leaves. Descending one generation reduces the diameter to
at most $\eta$ times the previous diameter. Thus if a bounded $S$
fails the branching test, for each fixed $\eta$ there are trees of
any specified depth in $S$ with arbitrarily small total diameter.
This follows by starting with a sufficiently deeper tree and
descending to the desired remaining depth.

\begin{prop}\label{treeavoid}
Let a nonempty compact $S$ fail the branching test. Fix a
nondecreasing control $\omega$ with $\omega(t)\to0$ as $t\downarrow0$.
For any $T\ge2$ and $\xi>0$ there is an open set $U$ of measure
less than $\xi$ meeting $f(S)$ for every $C^1$ function on the hull
of $S$ satisfying $f(S)\subseteq[0,1]$ and
\begin{equation}\label{bound}
    1/T\le f'\le T,\qquad
    |f'(x)-f'(y)|\le T\omega(|x-y|).
\end{equation}
One-sided derivatives suffice at the two endpoints.
\end{prop}

\begin{proof}
Choose a finite set $\mathcal C$ of positive numbers with the
interiors of $cJ_0$, $c\in\mathcal C$, covering $[1/T,T]$.
This is possible by compactness. Take $n,\delta$ from
Lemma~\ref{prob} with $\gamma=\xi/(2|\mathcal C|)$. Now choose
$\eta$ so small and then a corresponding depth-$n$ tree of diameter
$r$ so small that
\[
                T(\eta+\omega(r))<\delta\min\mathcal C .
\]
For a fixed $c\in\mathcal C$ give internal vertices independent
uniform shifts $\beta_v\in\T$ and define
\[
                R_v(y)=\frac{y}{cd_v}+\beta_v\pmod 1 .
\]
For fixed $y$ the marks have precisely the joint distribution
in Lemma~\ref{prob}. By projection of the compact constraints and
integration, the expected length of the subset of $[0,1]$ where
some path passes the enlarged tests for some common $t$ is less
than $\gamma$. Fix shifts with this length less than $\gamma$.
Take an open neighborhood of that compact subset of measure less
than $2\gamma$. Let $U$ be the union over $c$.

For a given $f$ fix a leaf $x_0$. Choose $c$ so that
$t=f'(x_0)/c\in J_0$. At each vertex examine
$R_v(f(a_v))$, represented by $r_v\in[0,1)$. If
$r_v\le1-t$, take the left branch. Otherwise take the right branch,
so that $r_v+t$ modulo one lies in $[0,t]$.
Let $z$ be the eventual leaf. At a left turn we have
$|f(z)-f(a_v)|\le T\eta d_v$, so its mark is within $T\eta/c$
of the tested mark. At a right turn,
\begin{align*}
 \left|\frac{f(z)-f(a_v)}{cd_v}-t\right|
 &\le \frac{|f(z)-f(b_v)|}{cd_v}
   +\frac1c\left|\frac{f(b_v)-f(a_v)}{d_v}-f'(x_0)\right|\\
 &\le T(\eta+\omega(r))/c .
\end{align*}
For the last step the entire hull of the leaves has diameter $r$.
Hence $R_v(f(z))$ passes the enlarged test at every turn of this
one path and the parameter is the same throughout. Since $f(z)$
belongs to $[0,1]$, it lies in $U$.
\end{proof}

\begin{cor}\label{branavoid}
Failure of the branching test implies avoidability under
$C^{1,\omega}$ diffeomorphisms, for every prescribed modulus.
The conclusion also covers maps defined just on the hull with
nonvanishing derivative and this local regularity.
\end{cor}
\begin{proof}
For increasing maps take Proposition~\ref{treeavoid} for each
integer $T\ge2$ with summable budgets. A map with positive continuous
derivative on the compact hull and the prescribed control satisfies
\eqref{bound} for some $T$. Include the analogous open sets for
the reflected source $-S$ to cover decreasing maps. The compact
complement in $[0,1]$ has the claimed property if the total cost
is smaller than $\xi$.
\end{proof}

\subsection{Infinite height, including singular maps}

\begin{lem}\label{height}
If $x\in S^{(j)}$ for compact $S\subset\R$, every neighborhood of
$x$ contains the leaves of a separated tree in $S$ of depth $j$
for every $0<\eta<1/4$.
\end{lem}
\begin{proof}
For $j=0$ take $x$. For the induction step choose two different
points of $S^{(j-1)}$ in the given neighborhood. If their distance
is $d$, choose neighborhoods of the two points of diameter less
than $\eta d/2$ and mutual distance at least $d/2$, contained in the
original neighborhood. Apply the induction hypothesis in each.
Any choice of one leaf from each subtree supplies suitable marks.
\end{proof}

Real analytic diffeomorphisms on a compact interval satisfy
\eqref{bound} with $\omega(t)=t$, upon reflection if necessary.
To cover arbitrary nonconstant analytic maps we must handle a
possible critical point at the common limit of the trees. There
is no uniform lower derivative bound in a punctured neighborhood
of such a point.

\begin{prop}[Critical point reduction]\label{critical}
Suppose $S$ is compact of infinite height and fix
$a\in\bigcap_{j\ge0}S^{(j)}$. Then $S$ is avoidable even for the
class of smooth maps on an open interval containing $S$ for which
$f^{(m)}(a)\ne0$ for some $m\ge1$.
\end{prop}

\begin{proof}
The intersection is nonempty by nested compactness. For a finite
union of closed sets the derived set of the union is the union of
the derived sets, by choosing a subsequence in one of the sets.
Inductively the same holds at every finite order. Apply this to
the parts of $S$ on the two closed half-lines about $a$. For one
sign $\epsilon\in\{-1,1\}$, the compact set
\[
               B=\{t\ge0:a+\epsilon t\in S\}
\]
has $0$ in every finite derived set. Indeed, one side works for
arbitrarily large orders and hence for all orders. For every
$l\ge1$, $B\cap[0,1/l]$ retains this property by locality near
zero. For integers $m,l\ge1$, the sets
\[
                 B_{m,l}=\{t^m:t\in B\cap[0,1/l]\}
\]
are compact and of infinite height by homeomorphism. Each fails
the branching test by Lemma~\ref{height}. Apply
Corollary~\ref{branavoid} to these countably many sets with modulus
$\omega_m(t)=t^{1/m}$ and summable costs. Intersect the compact
targets.

For a candidate $f$ take the least positive $m$ with
$f^{(m)}(a)\ne0$. Write $h(t)=f(a+\epsilon t)$. On the
nonnegative half-interval define
\[
                    g(y)=h(y^{1/m}).
\]
For $y=t^m>0$ we have $g'(y)=h'(t)/(mt^{m-1})$.
Taylor's integral formula extends $h'(t)/t^{m-1}$ to a smooth
function of $t$ at zero, with value $h^{(m)}(0)/(m-1)!$.
For $m=1$ this just says that $h'$ is smooth. The difference
quotient of $g$ at zero has the corresponding nonzero limit
$h^{(m)}(0)/m!$. On a short interval the extended derivative is
bounded away from zero and is H\"older of exponent $1/m$ in $y$,
since $|y^{1/m}-z^{1/m}|\le|y-z|^{1/m}$ for $y,z\ge0$.
Thus for sufficiently large $l$ the image $g(B_{m,l})$ is
excluded from containment in the chosen compact target. It is a
subset of $f(S)$, proving the claim.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
At the point $a$ in Proposition~\ref{critical}, every nonconstant
real analytic map on an interval about $S$ has some nonzero
positive-order derivative. Apply the proposition to any compact
copy of an infinite-height space. This proves $(1)\Rightarrow(2)$
and the avoidance assertion. The other implications were proved
in Section~\ref{placement}.
\end{proof}

The same negative conclusion holds simultaneously for all functions
nonconstant in a quasianalytic class on an interval containing the
source, even if their weights vary. Indeed flatness of $f-f(a)$
at $a$ would force constancy. Thus the countable reduction through
$m,l$ here does not require an enumeration of the possible weights.

\section[Approximate grids]{An obstruction for approximate additive grids}\label{grid}

We now turn to the signed sum in Theorem~\ref{mixed}.
The obstruction in Section~\ref{trees} uses sets with deep
branching. A finite sum of thin sequences may have bounded
branching and still exhibit many almost equal, repeated
differences. Here we build a small exceptional set that detects
those differences. The construction uses the reverse order of
column scales from \cite{Ganz}. We include the argument for
configurations with a fixed allowance for nonlinear error.

Write $\|x\|_{\T}$ for the distance of a real number from the
nearest integer. In this section all parameters are finite. In
particular the number of scales may depend on the size of the
exceptional set and on the derivative bound.

\begin{lem}[Finite configuration]\label{finite}
Given $T\ge2$ and $0<p<1/16$, there exist an integer $q\ge2$
and numbers $\rho\in(0,1/2)$ and $\sigma_0>0$ with the following
property. Suppose $z_0,z_1,\ldots,z_q\in\R$ satisfy
\begin{equation}\label{lac}
 \begin{split}
 r_j&=|z_j-z_0|>0\quad(1\le j\le q),\\
 r_1&<1/T,\qquad r_{j+1}\le\rho r_j\quad(1\le j<q).
 \end{split}
\end{equation}
There is a compact $E\subset[0,1]$, $|E|>1-4p$, containing no
configuration of points $x,w_i,y_{ij}$ with
\begin{align}
 r_i/T&\le |w_i-x|\le T r_i\quad(1\le i\le q),\label{rowbound}\\
 |y_{ij}-w_i-\tau(z_j-z_0)|&\le \sigma_0r_q\quad(1\le i<j\le q)
 \label{entrybound}
\end{align}
for one common $\tau\in[1/T,T]$.
\end{lem}

The points $x$ and $w_i$ need not be related by a common affine
map. The signs of their displacements are free. The tolerance in
\eqref{entrybound} is measured in units of the smallest scale.
There is no lower bound on the ratios in \eqref{lac}. Only some
early rows and some later columns in \eqref{entrybound} are needed.

\subsection{Choice of scales and the frequency list}

Put $L=T^2$. A normalized scale for index $j$ is $r_j/T$.
Then an allowed row displacement has magnitude between its
normalized scale and $L$ times that scale. Exactly the same
statement holds for $|\tau(z_j-z_0)|$.

Choose integers
\[
         K>8/p,\qquad C>100L/p,\qquad m=(2C)^K
\]
and an integer $H$ so large that
\begin{equation}\label{stages}
                     (1-(8L)^{-m})^H<p .
\end{equation}
Set $N=Hm$ and $q=N+1+HK$. Choose $\rho<1/2$ so small that
\begin{equation}\label{ratios}
    \frac{2L\rho}{1-\rho}<p/16,\qquad
    100LN\rho<p,\qquad 2L\rho<1 .
\end{equation}
Finally choose $0<\sigma_0<p/(64T)$. These choices precede the
points in \eqref{lac}.

For those points write $u_i=r_i/T$ for the first $N$ row scales
and $u_{N+1}=r_{N+1}/T$ for an intervening scale. The rows
$i=(s-1)m+l$ with $1\le l\le m$ form stage $s$, for
$1\le s\le H$. For the remaining indices set
\begin{align*}
 k(s,j)&=N+1+(H-s)K+j,\qquad 1\le j\le K,\\
 v_{sj}&=z_{k(s,j)}-z_0,\qquad d_{sj}=|v_{sj}|/T.
\end{align*}
All rows of stage $s$ use precisely these $K$ columns. Thus the
column scales occur in reverse order of the stages, and in
decreasing order within each stage.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=1cm]
\foreach \i/\lab in {0/1,1/2,2/3}{
 \draw[ink,fill=ink!7] (1.55*\i,0) rectangle ++(1.35,0.76)
     node[midway] {$R_{\lab}$};
 \draw[pine,fill=pine!9] (9.35-1.55*\i,0) rectangle ++(1.35,0.76)
     node[midway] {$C_{\lab}$};
 \draw[->,ink] (1.55*\i+0.675,0.76) to[out=90,in=90,looseness=0.5]
        (10.025-1.55*\i,0.76);
}
\draw[rust,thick] (5.35,-0.1)--(5.35,0.95);
\node[below,rust] at (5.35,-0.10) {$u_{N+1}$};
\draw[->,ink] (0,-1)--(10.7,-1) node[midway,below] {decreasing scales};
\end{tikzpicture}
\caption{The row blocks and column blocks for three stages.
Frequencies assigned at later stages are small on every column
scale of an earlier stage.}
\label{fig:blocks}
\end{figure}

At stage $s$ enumerate the $m$ digit vectors
$(b_1,\ldots,b_K)\in\{0,\ldots,2C-1\}^K$. For the vector of
index $l$ assign the frequency
\begin{equation}\label{correction}
                 B_{s,l}=\sum_{j=1}^K\frac{b_j}{C d_{sj}} .
\end{equation}
Put $B_{s,0}=0$ as a separate label. No distinctness of frequencies
is required. Let $\theta_j=j/K$.

\begin{lem}\label{tune}
For every $A\in\R$ and $\tau\in[1/T,T]$, some $1\le l\le m$
satisfies
\[
     \|(A+B_{s,l})\tau v_{sj}-\theta_j\|_{\T}<p/8
                       \qquad(1\le j\le K).
\]
Moreover
\begin{align}
 L\max_jd_{sj}\sum_{a>s}\max_l B_{a,l}&<p/16,\label{later}\\
 \sum_s\max_l B_{s,l}&\le 4T/r_q.\label{totalfreq}
\end{align}
\end{lem}
\begin{proof}
Choose the digits in order $K,K-1,\ldots,1$. With all preceding
choices kept fixed, the contribution of $b_j$ on column $j$ has
step of magnitude
\[
                  \frac{\tau |v_{sj}|}{C d_{sj}}
                            =\frac{\tau T}{C}\in[1/C,L/C].
\]
The available steps have one sign and extend past a full period.
Thus one of them approximates the desired residual phase with
error at most $L/C$ on the circle. Once this is done the sum of
the remaining contributions to the same column is at most
\[
                     2L\sum_{i<j} d_{sj}/d_{si}
                   \le\frac{2L\rho}{1-\rho}.
\]
The sum of these two errors is less than $p/8$. The same estimate
applies regardless of the signs of the $v_{sj}$.

Every column in a later stage $a>s$ has larger scale than every
column of $s$. Starting with the largest scale in $s$ and moving
backward along the preceding column list, the ratios to those
larger scales are bounded by $\rho,\rho^2,\ldots$. This gives
\eqref{later} by the same geometric series. Finally the sum of
the stage maxima is bounded by twice the sum of the reciprocals
of the column scales. The latter sum is at most
$(T/r_q)/(1-\rho)$, proving \eqref{totalfreq}.
\end{proof}

\subsection{Masks that assign a chosen frequency to a row}

For every row $i$ use a periodic union $M_i$ of half-open intervals
of length $u_i/2$, with period $4Lu_i$. Choose its shift uniformly
on one period, independently between rows. For each stage define
$I_s(y)$ to be the first local index $l$ for which
$y\notin M_{(s-1)m+l}$, and use the label $0$ if no such index
exists. For every fixed $y$,
\[
              \Pr(I_s(y)=0)=(8L)^{-m}.
\]
Events at distinct stages are independent. By \eqref{stages} and
integration, some choice of the shifts leaves a set of measure
less than $p$ in $[0,1]$ on which no stage has label zero. Discard
that set and keep these shifts fixed.

Also discard all points of $[0,1]$ within distance $2L u_{i+1}$
of any endpoint of $M_i$, for $i=1,\ldots,N$. This uses the
intervening scale for the last row. To check the cost, observe that
$u_i<1/L$, and that $2L u_{i+1}<u_i$. In an interval of length
$1+2u_i$ each of the two endpoint progressions has at most
$1+(1+2u_i)/(4Lu_i)$ points. Thus fewer than $10/u_i$ endpoints
can contribute for each row. Their total discarded length is at
most
\[
       \sum_{i=1}^{N}40L u_{i+1}/u_i \le 40LN\rho<p .
\]
The endpoint condition guarantees that a displacement of magnitude
at most $L u_{i+1}$ keeps each surviving point on its original
side of every boundary of mask $i$.

For $y\in\R$ put
\[
                         B(y)=\sum_{s=1}^H B_{s,I_s(y)} .
\]
This is measurable, since there are only finitely many masks.
Discard finally the points satisfying
\begin{equation}\label{delete}
                        \|B(y)y+\gamma\|_{\T}\le p/2 .
\end{equation}
Averaging over a uniform $\gamma\in\T$ gives a choice costing
at most $p$ in $[0,1]$. Inner regularity gives a compact subset
$E$ of the survivors with $|E|>1-4p$.

\subsection{Verification for a surviving configuration}

Suppose all the indicated points of Lemma~\ref{finite} are in $E$.
Choose a stage $s$ for which $I_s(x)=0$. Fix its row $i=(s-1)m+l$.
For each $h<i$, the displacement from $x$ to $w_i$ is at most
$Lu_i\le Lu_{h+1}$, so $w_i$ agrees with $x$ on the membership
test for $M_h$. At mask $i$, however, $x$ belongs to $M_i$, and
\[
                       u_i\le|w_i-x|\le L u_i.
\]
This is larger than the length of one interval and smaller than
the gap between successive intervals. Therefore $w_i\notin M_i$.
In particular $I_s(w_i)=l$.

Let $y=y_{i,k(s,j)}$ be a column entry of that row.
By \eqref{entrybound}, with $d=d_{sj}$,
\[
 |y-w_i|\le Ld+\sigma_0r_q\le (L+\sigma_0T)d
                           \le 2L\rho u_{N+1}<u_{N+1}.
\]
All the labels at $y$ are those at $w_i$ by the endpoint margins
at $w_i$. We have proved that
\begin{equation}\label{labelidentity}
 B(y)=B(w_i)=A+B_{s,l}+R_l,\qquad
 A=\sum_{a<s}B_{a,I_a(x)},\qquad
 0\le R_l\le\sum_{a>s}\max_h B_{a,h}.
\end{equation}
Importantly $A$ is independent of the row $l$. The unknown
remainder $R_l$ can depend on it, but is small on its columns.

Choose $l$ by Lemma~\ref{tune} using $A$ and the common $\tau$,
and keep that row fixed. Then for all its assigned $j$,
\begin{align*}
 \|B(y)y-B(w_i)w_i-\theta_j\|_{\T}
 &\le \|(A+B_{s,l})\tau v_{sj}-\theta_j\|_{\T}\\
 &\quad+R_l Ld_{sj}+B(w_i)\sigma_0 r_q\\
 &<p/8+p/16+p/16=p/4 .
\end{align*}
The terms are bounded by the tuning estimate, \eqref{later} and
\eqref{totalfreq}, respectively. Among the $K$ points
$B(w_i)w_i+\gamma+\theta_j$ on the circle one is within $1/(2K)$
of zero. As $p/4+1/(2K)<p/2$, its corresponding entry satisfies
\eqref{delete}, a contradiction. This completes the proof of
Lemma~\ref{finite}.

\begin{cor}[An affine consequence]\label{affine}
For every infinite compact $A\subset\R$, $A+A$ is avoidable
under all nondegenerate affine maps.
\end{cor}
\begin{proof}
Fix $T,p$ and take $z_0$ an accumulation point of $A$ in $A$.
Choose $z_1,\ldots,z_q\in A$ successively so that \eqref{lac}
holds. For $f(t)=b+\tau t$ with $1/T\le\tau\le T$ use
\[
          x=f(2z_0),\quad w_i=f(z_i+z_0),\quad
          y_{ij}=f(z_i+z_j).
\]
The entry errors vanish. Lemma~\ref{finite} excludes every such
image. Apply it also to $-A$ for negative slopes. Intersect the
compact targets for all integral $T\ge2$ and the two signs, assigning
losses with arbitrarily small sum.
\end{proof}

\begin{rem}
This special case of \cite{Ganz} illustrates why a small derivative
variation in \eqref{maps} has mathematical content. One could take
$\eps$ arbitrarily small for the positive assertion on $A+A$, but
could not simply require $u=0$. The parameters $a,\lambda$ may
change as $\eps$ tends to zero, and a limit of admissible maps
need not remain nondegenerate.
\end{rem}

\section[Mixed variables]{When a mixed input forces avoidance}\label{mixture}

The frequency construction applies when the nonlinear entry errors
are small compared with the smallest of a finite list of scales.
For a mixed function the right cluster is typically centered away
from zero. Subtracting that center before comparing the scales
allows all lower-order terms to cancel.

\subsection{A nonconstant coefficient}

Let $F$ on an open box containing $A^d$ satisfy \eqref{dc}
for one weight satisfying \eqref{div}. Throughout this section
$A$ is an arbitrary infinite compact subset of $\R$. Write
$S=F(A^d)$. Suppose $F$ is not additively separable. Thus $d\ge2$.
Some first derivative depends on the other coordinates. Indeed,
if each derivative were a function of its own coordinate only,
integrating along the coordinate axes would express $F$ as a sum
of unary functions. Permute coordinates and write $F(x,y)$,
where $y$ is the last scalar variable and $\partial_y F$ depends
on $x$.

Fix an accumulation point $a\in A$, and put
\[
                     c_j(x)=\frac1{j!}\partial_y^j F(x,a).
\]

\begin{lem}\label{coefficient}
Some $c_m$, $m\ge1$, is nonconstant on the open box of the
$x$ coordinates. For the least such $m$, $c_m(A^{d-1})$ is
infinite and compact.
\end{lem}
\begin{proof}
Otherwise all positive-order coefficients would be independent
of $x$. For any fixed $x,x'$ the function
\[
       y\longmapsto F(x,y)-F(x',y)-F(x,a)+F(x',a)
\]
would have zero jet at $a$. Quasianalyticity in $y$ gives zero
identically, contradicting the choice of the last coordinate.

The function $c_m$ satisfies \eqref{dc} on compact subboxes
with the shifted weight $M^{[m]}$. If its values on the product
were finite, each slice with the other coordinates in $A$ would
take one of those values on an infinite subset of $A$ having an
accumulation point in $A$. The one-variable uniqueness established
in Section~\ref{levels} would make that slice constant on its
interval. Its value would still belong to the same finite set.
Free the coordinates successively in this manner. At each step
the other already freed coordinates may be fixed arbitrarily.
We conclude that $c_m$ takes finitely many values on the entire
box. Connectedness and continuity force constancy. Compactness
of the image of $A^{d-1}$ is immediate.
\end{proof}

\subsection{A cluster with a controlled smallest gap}

Fix $T\ge2$ and $p$ as in Lemma~\ref{finite}. Let $q,\rho,\sigma_0$
be its constants. Choose $x_0\in A^{d-1}$ with $c_m(x_0)$ an
accumulation point of $c_m(A^{d-1})$. Choose $x_1,\ldots,x_q$
in this product so that, writing $a_j=c_m(x_j)-c_m(x_0)$,
\[
                 0<|a_{j+1}|\le(\rho/2)|a_j|,\qquad a_1\ne0 .
\]
The choices are finite and precede the small parameter $t$.
For nonzero $t$ with $a+t\in A$ define
\begin{equation}\label{zchoice}
           z_j(t)=F(x_j,a+t)-F(x_j,a)\in\Delta S
                               \qquad (0\le j\le q).
\end{equation}
By the minimality of $m$, subtracting $z_0(t)$ cancels every
Taylor coefficient below $m$, including the constant terms
in the differences. Hence
\[
            z_j(t)-z_0(t)=t^m\big(a_j+O(|t|)\big)
                                   \qquad (1\le j\le q).
\]
The error is uniform over this finite list by ordinary Taylor
expansion through order $m$. For sufficiently small such $t$ the
scales $r_j=|z_j(t)-z_0(t)|$ satisfy \eqref{lac} and
\begin{equation}\label{boundedratio}
               r_1/r_q\le 3|a_1/a_q|,\qquad r_1\longrightarrow0.
\end{equation}
The first bound may be extremely large, but it is independent
of $t$. The common center $z_0(t)$ tends to zero and can be
much larger than $r_1$.

\begin{ex}
Take $F(x,y)=y+xy^3$ at an accumulation point $a=0$.
Then $m=3$ while $z_0(t)=t+x_0t^3$. A Taylor error controlled
using distances from zero rather than from $2z_0(t)$ can dwarf
the scale $|t|^3$ even for a Lipschitz derivative. The row centers
in the next proof permit the use of the translated cluster.
\end{ex}

\subsection{Nonlinear entries}

\begin{prop}\label{localmixed}
Under the nonseparability hypothesis, for each fixed modulus
$\omega$ and $\xi>0$ there is one compact $E\subseteq[0,1]$
of measure $>1-\xi$ with the following property. No function
$g$ defined on $D(S)$ and extending to a $C^{1,\omega}$ function
near zero with $g'(0)\ne0$ has $g(D(S))\subset E$.
\end{prop}
\begin{proof}
First fix bounds on the neighborhood and derivative. Take an
integer $T\ge2$ and suppose that \eqref{bound} holds on
$[-1/T,1/T]$ for an extension of $g$. Use \eqref{zchoice} for
$T,p$ and choose $t$ sufficiently small. Then all sums $z_i+z_j$
lie in this interval, and by \eqref{boundedratio} we can arrange
\begin{equation}\label{linearerror}
                     T r_1\omega(2r_1)\le\sigma_0r_q.
\end{equation}
Here and for the rest of the proof $z_j=z_j(t)$. The choice of
$t$ is uniform for all $g$ with the specified bounds.

Use
\[
        x=g(2z_0),\quad w_i=g(z_i+z_0),\quad
        y_{ij}=g(z_i+z_j),\quad \tau=g'(2z_0).
\]
All arguments of $g$ belong to $D(S)$. Condition \eqref{rowbound}
follows from the mean value theorem. On the segment from
$z_i+z_0$ to $z_i+z_j$ every point is within $2r_1$ of $2z_0$.
Thus
\[
 \big|y_{ij}-w_i-\tau(z_j-z_0)\big|
        \le T |z_j-z_0|\omega(2r_1)\le \sigma_0r_q .
\]
Lemma~\ref{finite} excludes all these images in a single target of
loss less than $4p$. A negative derivative is handled by applying
this conclusion to $t\mapsto g(-t)$, since $D(S)$ is symmetric.
Every indicated germ with nonzero derivative meets one of these
bounds, up to sign, on $[-1/T,1/T]$ for sufficiently large $T$.
Intersect the compact targets for all integral $T$ with summably
small $p$.
\end{proof}

The local conclusion gives a useful extra freedom. The exceptional
set can be chosen before fixing a translate of the configuration
in the domain of a larger function.

\begin{cor}\label{translated}
Let $B\subset\R$ be an infinite compact set. Then $D(S)+B$
is avoidable under every nonconstant real analytic function on
an open interval about the source. The same compact target
works for all such $B$.
\end{cor}
\begin{proof}
Use the target from Proposition~\ref{localmixed} with
$\omega(t)=t$. For any such analytic $f$, there exists $b\in B$
with $f'(b)\ne0$. Indeed $B\subset D(S)+B$ since $0\in D(S)$.
Zeros of $f'$ on all of $B$ would accumulate at an interior point
and force $f$ to be constant. Apply the proposition to
$g(t)=f(b+t)$. Its derivative is locally Lipschitz near zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mixed}]
If $F$ is additively separable, choose its summands by fixing all
but one coordinate at a base point of the box, subtracting the
necessary constants. They inherit the stated input class.
Independence of the choices makes $S$ exactly a sum of unary
images. The positive statement of Section~\ref{placement} then
applies to each linear sum and even to any finite collection of
them. This proves (2), which implies (3) and (4).

If $F$ is not additively separable, Proposition~\ref{localmixed}
gives the negative statement for diffeomorphisms. Moreover $S$ is
infinite, since otherwise the argument freeing coordinates in
Lemma~\ref{coefficient} would show that $F$ is constant.
Taking $B=S$ in Corollary~\ref{translated} gives the other negative
statement. This completes the equivalence in both the analytic and
the quasianalytic input cases.
\end{proof}

\begin{rem}
The fifth summand in (4) has just one purpose. It supplies a
translate where the derivative of the candidate map is nonzero.
For the fourfold test in (3) it suffices that a candidate analytic
map have nonzero derivative at zero. The argument does not determine the optimal number of summands
in either output class.
\end{rem}

\section[Input regularity]{The opposite side of the input threshold}
\label{weights}

We now assume \eqref{weight} and
\begin{equation}\label{convseries}
                      \sum_{j\ge1}1/\mu_j<\infty.
\end{equation}
The input class admits localized bumps that can insert arbitrary
finite separated trees along a subsequence. The same construction
will later provide output maps with a prescribed constant derivative
on the embedded set.

\subsection{A step and a bump}

\begin{lem}\label{step}
There exists a smooth function $U$ equal to zero on a neighborhood
of $(-\infty,0]$ and equal to one on a neighborhood of
$[1,\infty)$ such that, with $B_j=\|U^{(j)}\|_\infty$,
\begin{equation}\label{little}
                         (B_j/M_j)^{1/j}\to0 .
\end{equation}
There is also a smooth real $W$ supported in $(-1,1)$ with
$W(0)=1$ and the same limit for its derivatives.
\end{lem}

\begin{proof}
Choose $L_j\ge1$ tending to infinity so slowly that
$\sum L_j/\mu_j<\infty$. For example, along successive disjoint
blocks with starting indices $n_r$ for $r\ge2$ chosen so that
$\sum_{j\ge n_r}1/\mu_j<2^{-r}$, take $L_j=r$, and use $1$
before the first such block. Take $a_j=cL_j/\mu_j$, choosing
$c>0$ so that $\sum a_j<1/2$.

Let $U$ be the cumulative distribution function of $1/2$ plus a
sum of independent centered uniforms of lengths $a_j$. Its
transition occurs in $[1/4,3/4]$. For each $j$ the remaining
tail after the first $j$ variables has a continuous distribution
function, by the presence of at least one interval average.
Applying the first $j$ averages and differentiating as in
Lemma~\ref{window} gives
\[
             B_j\le\frac{2^j}{a_1\cdots a_j}
                  =\frac{(2/c)^j M_j}{L_1\cdots L_j}.
\]
Since $(L_1\cdots L_j)^{1/j}\to\infty$, this proves
\eqref{little}. All derivatives exist continuously by the
finite-difference argument for each $j$. Finally
$W(x)=U(x+1)-U(x)$ has the asserted support and value at zero.
Its derivatives satisfy the same root limit.
\end{proof}

The vanishing root bound is stronger than one bound of the form
$C R^jM_j$. It permits arbitrary rescaling of a bump at the cost
of changing its amplitude, with no new common exponential factor
in the derivative estimates.

\subsection{Encoding trees with small amplitudes}

\begin{proof}[Completion of Theorem~\ref{threshold}]
Only the assertion under \eqref{convseries} remains. Choose
distinct $a_i\in A$ converging to a further point $a\in A$
and pairwise disjoint intervals $(a_i-r_i,a_i+r_i)$ avoiding
$a$. This can be done since each $a_i$ is isolated in this
selected convergent sequence. For each $i$ put
\[
            D_i=\sup_{j\ge0}
               \frac{r_i^{-j}\|W^{(j)}\|_\infty}{M_j}.
\]
This is positive and finite by Lemma~\ref{step}. Let
$b_i=2^{-i}/D_i$.

Partition the positive integers into successive blocks of sizes
$2^n$ for $n=1,2,\ldots$. On the block for $n$ assign values
$v_i$ of magnitude at most the least $b_i$ on the block,
forming the leaves of a depth-$n$ separated tree of parameter
$\eta_n=2^{-n-3}$. To see existence directly, begin with a
singleton. To increase the depth, place two scaled copies of the
previous finite set near $-1$ and $1$ with diameters less than
$\eta_n/2$ and gap greater than one. After $n$ steps rescale
the whole tree to the allowed interval. Separation is invariant
under this last rescaling.

Define
\[
                g(x)=\sum_{i\ge1}v_i W((x-a_i)/r_i).
\]
The $j$th derivative of the $i$th term is bounded by $2^{-i}M_j$,
for every $j\ge0$. Uniform convergence at all orders proves
smoothness with $\|g^{(j)}\|_\infty\le M_j$. Disjoint supports
give $g(a_i)=v_i$. Given a depth and a separation parameter,
a sufficiently late block contains a tree of at least that depth
with smaller parameter. Hence $g(A)$ fails the branching test.
Corollary~\ref{branavoid} proves avoidability for $C^{1,1}$
diffeomorphisms, as claimed.
\end{proof}

\begin{ex}
For Gevrey inputs $M_j=(j!)^s$, $s\ge1$, the threshold
is $s=1$. Already at any $s>1$ one unary input can destroy
universality, whatever infinite compact source is chosen. On the
other hand, weights with quotients $j(1+\log j)$ satisfy
\eqref{div} by the integral test. Thus the positive result also
includes classes with larger derivative allowances than those
of analytic functions.
\end{ex}

\section[Two tests for linear sums]{An intrinsic criterion with a fixed modulus}
\label{criterion}

Theorem~\ref{main} permits the choice of a homeomorphic copy.
We turn to the different problem of testing a given compact
subset $A\subset\R$. We retain the independent summands and
fix the modulus of continuity of the derivative. In this setting
the obstructions already proved have a common converse.

Write $\psi(t)=t\omega(t)$, and let $\SSS(A)$ be the family of all
finite real linear sums of copies of $A$. The function $\psi$ is
continuous and strictly increasing from zero to infinity, with
$\psi(t)=o(t)$ at zero. Concavity gives the useful inequalities
\begin{equation}\label{concave}
   \omega(ct)\le c\omega(t),\quad
   \psi(ct)\le c^2\psi(t)\quad (c\ge1).
\end{equation}
For a nonempty compact $S$ consider the two conditions
\begin{enumerate}
\item[(B)] $S$ is bounded in branching in the sense of
Section~\ref{trees}.
\item[(D)] For some $N$ and all sufficiently small $r>0$ the set
\[
                    (S-S)\cap[-r,r]
\]
is covered by $N$ intervals of length $\psi(r)$.
\end{enumerate}

\begin{thm}[Fixed derivative modulus]\label{fixed}
For nonempty compact $A$ the following statements are equivalent.
\begin{enumerate}
\item Every $S\in\SSS(A)$ is universal for increasing
$C^{1,\omega}$ diffeomorphisms of the line.
\item Every $S\in\SSS(A)$ satisfies (B) and (D).
\item In (1) for every $\eps>0$ the map can also be required
to satisfy, for some $\lambda>0$,
\begin{equation}\label{relative}
 \begin{split}
 f'|_S&=\lambda,\qquad
      \sup_{x\in\R}|f'(x)/\lambda-1|<\eps,\\
 |f'(x)-f'(y)|&\le\eps\lambda\omega(|x-y|)
                         \qquad(x,y\in\R).
 \end{split}
\end{equation}
\end{enumerate}
For an individual $S$, (B) and (D) suffice for the placement
in (3). Failure of (B) makes $S$ avoidable. Failure of (D)
makes $D(S)$ avoidable, in both cases even with either orientation
of the diffeomorphism.
\end{thm}

Condition (D) concerns an entire difference set, including differences
made at distant source locations. It is particularly sensitive to
repeated small patterns. We first prove its necessity for the
family of sums.

\subsection{Extracting a finite cluster}

\begin{lem}\label{ramsey}
Given $q\ge2$ and $0<\rho<1/2$, there is an integer $M$ such
that every set of $M$ distinct real numbers contains some
$z_0,\ldots,z_q$ with
\[
                 0<|z_{j+1}-z_0|\le\rho |z_j-z_0|
                            \quad(1\le j<q).
\]
\end{lem}
\begin{proof}
Color each increasing triple $a<b<c$ by which of
$b-a<\rho(c-b)$ and $c-b<\rho(b-a)$ holds, using a third color
when neither holds. By the finite Ramsey theorem \cite{Ramsey}
we can force a homogeneous subset of size exceeding both $q+1$
and $2+2/\rho$.

In the third color, let $u<v$ be any adjacent pair in the subset
with extreme points $a_*,c_*$. Applying the condition to
$a_*,u,v$ when possible gives $u-a_*\le(v-u)/\rho$. The same
inequality holds trivially if $a_*=u$. Likewise
$c_*-v\le(v-u)/\rho$. Hence every adjacent gap is at least
$\rho/(2+\rho)$ times the diameter. This contradicts the size
of the subset. For the first color take $z_0$ the least point,
and list $q$ others in decreasing order. Applying the first
inequality to $z_0,z_{j+1},z_j$ gives the conclusion.
Use the greatest point and the reverse order for the second color.
\end{proof}

\begin{prop}\label{diffavoid}
If $S$ fails (D), $D(S)$ is avoidable for
$C^{1,\omega}$ diffeomorphisms.
\end{prop}

\begin{proof}
Fix $T,p$ and use Lemma~\ref{finite}. Let $B>8T/\sigma_0$.
For arbitrarily small $r>0$ the set $(S-S)\cap[-r,r]$ contains
arbitrarily many points separated by at least $B\psi(r)$.
Otherwise a maximal such separated set would have uniformly
bounded size for all sufficiently small $r$. Intervals of radius
$B\psi(r)$ about its members would cover the set. Subdivision
into intervals of length $\psi(r)$ costs a bounded factor and
would give (D).

Use Lemma~\ref{ramsey} on such a separated set, taking
$2r<1/T$. The resulting cluster satisfies \eqref{lac} and
$r_q\ge B\psi(r)$. For a map satisfying \eqref{bound} on the
hull of $D(S)$ put
\[
  x=f(2z_0),\qquad w_i=f(z_i+z_0),\qquad
  y_{ij}=f(z_i+z_j),\qquad \tau=f'(2z_0).
\]
By the mean value theorem the row conditions hold and
\[
 \begin{split}
 |y_{ij}-w_i-\tau(z_j-z_0)|
       &\le 2rT\omega(4r)\\
       &\le 8T\psi(r)\le \sigma_0 r_q.
 \end{split}
\]
The points of a surviving image would contradict
Lemma~\ref{finite}. Intersect over integral $T\ge2$ with summable
losses. The set $D(S)$ is symmetric and hence the increasing
case suffices.
\end{proof}

Since $S\in\SSS(A)$ implies $D(S)\in\SSS(A)$, this proposition
and Corollary~\ref{branavoid} prove $(1)\Rightarrow(2)$ of
Theorem~\ref{fixed}.

\begin{ex}\label{exampleD}
Take $S=\{0\}\cup\{4^{-j}:j\ge1\}$. At any split with chosen
leaves $a<b$, every other point of $S$ is at distance at least
$3b/4$ from $b$. The child containing $b$ must be a singleton
when $\eta<1/4$. Thus (B) holds. For $\omega(t)=t^\alpha$,
$\alpha>0$ with $\alpha\le1$, let $r=4^{-j}$. The distinct
points $4^{-i}$ with
\[
                  j\le i\le \lfloor(1+\alpha)j\rfloor-1
\]
belong to $(S-S)\cap[-r,r]$. Adjacent ones differ by more than
$r^{1+\alpha}$. Their number is unbounded, so (D) fails.
The two tests capture different information.
\end{ex}

\subsection{A single test for all shifts}

We develop the sufficiency proof for a general gauge $\chi$ that
is continuous, strictly increasing from zero to infinity and
satisfies $\chi(t)=o(t)$ at zero. In (D) replace $\psi$ by
$\chi$, obtaining condition $(D_\chi)$. The reason for this
generality is that the smooth construction in Section~\ref{flat}
uses a gauge decaying faster than every power.

Fix a compact $S$ satisfying $(D_\chi)$ and write
$D=S-S$, $D_0=\diam S>0$. The singleton case is immediate by
an affine map. For $c>0$, $\lambda>0$ and nonempty compact
$F\subset[0,1]$ let
\[
 \begin{split}
 G(F)=\{y\in F\mid &\dist(y+\lambda d,F)\le\lambda c\chi(|d|)\\
                 &\text{for every }d\in D\}.
 \end{split}
\]
Set $G(\varnothing)=\varnothing$. This set is compact, since for
fixed $d$ the inequality is closed. The test asks for an approximate
translate for every possible displacement in the entire source.

\begin{lem}[One step in the target]\label{charge}
There is a finite constant $C\ge1$ depending only on $S,\chi,c$
and the covering bound, independent of $\lambda$ and $F$, such that
\begin{equation}\label{loss}
           |[0,1]\setminus G(F)|\le
                C|[0,1]\setminus F|+2\lambda D_0 .
\end{equation}
\end{lem}
\begin{proof}
For nonempty $F$ any $y\in F$ whose translate $y+\lambda d$
exits $[0,1]$ is within $\lambda D_0$ of an endpoint. For other
failures charge $y$ to a component $I$ of $[0,1]\setminus F$
containing the offending $y+\lambda d$. A component meeting a
boundary point is taken relatively open in $[0,1]$. If it has
length $\ell$, then
\[
                     \lambda c\chi(|d|)<\ell,
\]
since there is a point of $F$ at one of its endpoints.

Choose $R>0$ so $(D_\chi)$ holds at every scale at most $R$.
For $|d|\le R$ put
\[
                  r=\min\{R,\chi^{-1}(\ell/(\lambda c))\}.
\]
All the relevant $d$ belong to $D\cap[-r,r]$, covered by $N$
intervals of length $\chi(r)\le\ell/(\lambda c)$. For each such
interval $J$ the possible starting points lie in $I-\lambda J$,
an interval of length at most $\ell(1+1/c)$. The total cost for
these shifts is at most $N(1+1/c)\ell$.

For $|d|>R$ we have $\ell>\lambda c\chi(R)$ and all starting
points charged to $I$ lie within $\lambda D_0$ of $I$. Their
measure is at most
\[
       \ell+2\lambda D_0\le
             \ell\left(1+\frac{2D_0}{c\chi(R)}\right).
\]
Summing over the disjoint gaps, adding the initially missing set
and the two boundary portions gives \eqref{loss}. For $F$ empty
the inequality follows directly.
\end{proof}

In particular this argument does not have to sum a sequence of
relative errors over source scales. Each gap is paid for with
a fixed multiple of its own length, irrespective of how many
different small differences can reach it.

\subsection{A preferred child in each source piece}

\begin{lem}\label{pieces}
Assume (B) and $(D_\chi)$ for $S$. There is a rooted tree of compact
pieces, starting with $S$, such that every nonsingleton piece $P$
is partitioned into finitely many nonempty compact children.
There are constants $0<\eta<1/4$ and $\kappa>0$ such that if
$r=\diam P$ then
\begin{enumerate}
\item each child has diameter at most $\eta r$,
\item two distinct children have distance at least $\kappa r$.
\end{enumerate}
One child can be designated preferred at each split so that every
branch, finite or infinite, takes at most $k$ nonpreferred steps,
for a common finite $k$.
\end{lem}

\begin{proof}
Fix $\eta$ for (B) and an excluded depth $n$. For a small piece of
diameter $r$ use the covering by $N$ intervals supplied by
$(D_\chi)$ for the entire $D\cap[-r,r]$. Within $(0,1)$ select
$N+1$ disjoint closed bands $[\eta t_i,t_i]$ of positive length,
separated by positive gaps. This is possible by choosing
$t_{i+1}<\eta t_i$. On rescaling the bands by $r$ the least
gap is a fixed positive multiple of $r$. As $\chi(r)=o(r)$,
each of the covering intervals meets at most one band for all
sufficiently small $r$. Thus some rescaled band $[\eta t,t]$,
with $t=rt_i$, misses $D$.

Declare $x,y\in P$ equivalent if $|x-y|<\eta t$. Two such
successive distances give a total distance less than
$2\eta t<t$. Its absence from the forbidden band makes it
less than $\eta t$, proving transitivity. The classes are open
and closed in $P$, and compactness leaves only finitely many.
Each has diameter at most $\eta t\le\eta r$ and distinct classes
are separated by more than $t$. The ratio $t/r$ is bounded
below by $\min_i t_i>0$.

For pieces larger than the threshold just used, (B) implies that
$S$ contains no interval, since a nondegenerate interval supports
separated trees of arbitrary depth by taking two small subintervals
at every step. The complement of $S$ is therefore dense. Make
finitely many cuts outside $S$ to partition each such piece into
compact pieces of diameter at most $\eta r$. Only boundedly many
initial levels require these cuts because the diameters decrease
geometrically. There are finitely many pieces at those levels.
Reduce $\kappa$, if necessary, to account for their positive
separation ratios, and take $\kappa\le1$.

For each small piece let its rank be the maximum depth of a
separated tree with parameter $\eta$ in the piece. This is an
integer between zero and $n-1$. If two children of the same
piece had the parent's rank, choose a maximizing tree in each.
Their leaf sets have diameters at most $\eta t$, and any two
leaves from opposite sets are separated by more than $t$.
Joining these trees contradicts maximality at the parent.
Designate the unique equal-rank child when there is one, and
otherwise any child. Every nonpreferred step between small pieces
decreases rank. In the finitely many preliminary levels choose
arbitrary preferred children and count all such levels in the
bound $k$. The asserted uniform bound follows.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\node (A) at (0,0) {$P$};
\node (B) at (-3,-1.3) {$P_1$};
\node (C) at (0,-1.3) {$P_2$};
\node (D) at (3,-1.3) {$P_3$};
\node (E) at (-1.2,-2.6) {$Q_1$};
\node (F) at (1.2,-2.6) {$Q_2$};
\draw[rust,->] (A)--(B) node[midway,above] {$-1$};
\draw[pine,thick,->] (A)--(C);
\draw[rust,->] (A)--(D) node[midway,above] {$-1$};
\draw[pine,thick,->] (C)--(E);
\draw[rust,->] (C)--(F) node[midway,right] {$-1$};
\node[pine,below] at (-1.2,-2.85) {same representative};
\node[rust,right] at (1.55,-2.6) {new representative};
\end{tikzpicture}
\caption{A preferred branch retains both the representative and the
index of the target set. Each other step consumes one available
application of Lemma~\ref{charge}.}
\label{fig:preferred}
\end{figure}

\subsection{Assigning values on the compact source}

\begin{prop}\label{assign}
Under the assumptions of Lemma~\ref{pieces} there are $k\ge1$
and $0<\kappa\le1$ depending only on $S$ and the partitions such
that for any $c>0$ and any positive-measure target $E$ there exist
$g:S\to E$ and $\lambda>0$ with
\begin{equation}\label{assignestimate}
 |g(y)-g(x)-\lambda(y-x)|
       \le 2k\lambda c\chi(|x-y|/\kappa)\qquad(x,y\in S).
\end{equation}
\end{prop}

\begin{proof}
First normalize a compact part of the target to $F_0\subset[0,1]$
of arbitrarily large relative measure by a positive affine map.
This is possible by density at a point, after passing to a
positive-measure compact subset. Define $F_{i+1}=G(F_i)$ for
$i=0,\ldots,k-1$. By Lemma~\ref{charge},
\[
 |[0,1]\setminus F_k|
  \le C^k |[0,1]\setminus F_0|
       + 2\lambda D_0\sum_{i=0}^{k-1} C^i .
\]
Choose $\lambda$ sufficiently small and the initial missing measure
sufficiently small that the right side is less than one. The constant
$C$ was independent of both choices. In particular $F_k$ is
nonempty.

For each piece $P$ of Lemma~\ref{pieces} use the point $p(P)$
obtained by following its preferred children until a singleton,
or by intersecting the infinite nested pieces along the preferred
branch. Diameters tend to zero, so this defines one representative.
The preferred child has the same representative.

Assign the root representative any value in $F_k$. Inductively,
given a representative $p(P)$ with assigned value $y\in F_i$,
keep both value and index for the preferred child. For a
nonpreferred child $Q$ put $d=p(Q)-p(P)\in D$. The bound on
the number of nonpreferred steps guarantees $i>0$. By the
definition of $F_i$ and compactness there is a value in
$F_{i-1}$ at distance at most $\lambda c\chi(|d|)$ from
$y+\lambda d$. Assign it to $p(Q)$ and use index $i-1$.
Representatives repeated down the tree make consistent assignments,
since the unique path containing such a point always takes the
preferred child from the first time it is a representative.

Every $x\in S$ follows a unique path that either terminates or
eventually takes only preferred steps. In either case the assigned
values define $g(x)\in F_0$. For distinct $x,y$ let $P$ be the
last common piece. Its diameter $r$ is at most $|x-y|/\kappa$.
Along each remaining path at most $k$ increments incur errors,
each bounded by $\lambda c\chi(r)$. The main terms telescope
to $\lambda(y-x)$. This proves \eqref{assignestimate}.
Undoing the positive affine change of target rescales both $g$
up to translation and $\lambda$ by the same positive factor,
leaving the estimate unchanged.
\end{proof}

\subsection{Extension across gaps}

We complete the proof of Theorem~\ref{fixed}. The next elementary
extension uses the special one-dimensional geometry of the gaps.
General questions of smooth extension from a closed set go back
to Whitney \cite{Whitney}. We need control of the derivative
relative to its value on the set, uniformly after any scaling of
the target.

\begin{lem}\label{extension}
Let $S$ be a compact set with $D_0=\diam S>0$. Suppose $g:S\to\R$
and $b,\lambda>0$ satisfy
\begin{equation}\label{whit}
        |g(y)-g(x)-\lambda(y-x)|
             \le b\lambda |y-x|\omega(|y-x|).
\end{equation}
There is a $C^1$ extension $f$ to the line with $f'|_S=\lambda$,
affine on the outer rays, such that
\begin{align}
 \sup_\R |f'/\lambda-1|&\le 2b\omega(D_0),\label{e1}\\
 |f'(y)-f'(x)|&\le 12b\lambda\omega(|y-x|)\qquad(x,y\in\R).
 \label{e2}
\end{align}
\end{lem}

\begin{proof}
For each bounded complementary interval $(u,v)$ of $S$ put
$\ell=v-u$ and $\alpha=(g(v)-g(u))/\ell$. Thus
$|\alpha-\lambda|\le b\lambda\omega(\ell)$. On $[u,v]$
use the primitive starting at $g(u)$ with derivative
\begin{equation}\label{cubic}
        D(x)=\lambda+6(\alpha-\lambda)t(1-t),
                       \qquad t=(x-u)/\ell.
\end{equation}
The integral of $6t(1-t)$ over $[0,1]$ is one, giving the
prescribed value at $v$. Use slope $\lambda$ on the two rays
with the prescribed endpoint values, and put $f=g$ and
$D=\lambda$ on $S$.

The proposed derivative $D$ satisfies \eqref{e1}, since
$6t(1-t)\le3/2$. For points in the same closed gap at distance
$h$, the difference in \eqref{cubic} is at most
\[
        6b\lambda (h/\ell)\omega(\ell)
                  \le 6b\lambda\omega(h)
\]
by concavity. For different gaps compare both values to $\lambda$
at the intervening endpoints. The distances to these endpoints
are at most the distance between the points, so \eqref{e2}
follows for $D$. This proves continuity.

To check differentiation at $x\in S$, approach first along $S$
and use \eqref{whit}. For $y$ in a gap take the endpoint $z$
between $x$ and $y$, allowing $z=x$. The error in
$f(z)-f(x)-\lambda(z-x)$ is bounded by \eqref{whit}.
The error in $f(y)-f(z)-\lambda(y-z)$ is bounded by
$|y-z|\sup_{[z,y]}|D-\lambda|$, with the segment understood
in either orientation. The same argument covers the outer rays.
After division by $|y-x|$ both terms tend to zero. Thus
$f'=D$ everywhere.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{fixed}]
Given $S$ satisfying (B) and (D), apply
Proposition~\ref{assign} with $\chi=\psi$. Equations
\eqref{assignestimate} and \eqref{concave} give \eqref{whit}
with $b=2k c\kappa^{-2}$. The constants $k,\kappa$ are fixed
before $c$ is chosen. Take $c$ small enough that
\[
       12b\max\{1,\omega(D_0)\}<\min\{\eps,1/2\}.
\]
Then Lemma~\ref{extension} gives \eqref{relative} and
$f'\ge\lambda/2$. The map is increasing onto the line by the
outer ray condition. Its inverse is $C^1$ with the same type of
modulus, since reciprocation is Lipschitz on the range bounded
away from zero and the inverse map is Lipschitz. Inequality
\eqref{concave} controls the rescaled modulus. For a singleton
use an affine function. This proves $(2)\Rightarrow(3)$.
Clearly (3) gives (1).
\end{proof}

\begin{cor}\label{fixedtop}
For each fixed modulus $\omega$, the compact metric spaces
admitting a homeomorphic copy $A$ for which all finite linear
sums are universal under $C^{1,\omega}$ diffeomorphisms are
exactly those of finite height. In the positive case $A$ can be
chosen inside any nonempty perfect set, and all the relative
estimates \eqref{relative} can be imposed.
\end{cor}
\begin{proof}
If the height is infinite use Lemma~\ref{height} and
Corollary~\ref{branavoid}. If finite, take the analytic copy of
Theorem~\ref{main}. On each compact interval every analytic
derivative is Lipschitz, and $\omega(t)$ dominates a positive
multiple of $t$ on every bounded interval by concavity.
Thus every sum is universal with the required regularity, and
Theorem~\ref{fixed} gives the strengthened estimates.
\end{proof}

This implication uses two different maps. The analytic map
supplies universality, so the intrinsic tests follow by necessity.
The second construction has constant derivative on the sum and
uses those tests. For infinite $A$ one generally cannot impose
both regularity requirements on the same map, as we show next.

\section[Constant derivative]{Constant derivative on the source}\label{flat}

Let $M$ satisfy \eqref{weight}. We impose the estimates \eqref{dc}
on the realizing map on compact intervals, including order zero.
No estimates for the higher derivatives of its inverse are
required, although the inverse will be smooth.

\begin{thm}[Output threshold]\label{output}
Let $X$ be an infinite compact metric space. The following
conditions are equivalent.
\begin{enumerate}
\item Some homeomorphic copy $A$ in the line has the following
property. Every $S\in\SSS(A)$ and every positive-measure
measurable target $E$ admit an increasing smooth diffeomorphism
$f\in\E^{\{M\}}(\R)$ with $f(S)\subset E$ and $f'$ constant on $S$.
\item The space $X$ has finite height and $\sum_j1/\mu_j<\infty$.
\end{enumerate}
When (2) holds, $A$ may be chosen inside any specified nonempty
perfect set. For each sum and target and any $\eps>0$ we can
require, with $\lambda=f'|_S>0$,
\begin{align}
 \sup_{\R}|(f-\lambda\id)^{(j)}|&\le\eps\lambda M_j
                                    &&(j\ge1),\label{flatbound}\\
 f^{(j)}|_S&=0 &&(j\ge2).\label{flatzero}
\end{align}
\end{thm}

\begin{proof}[Necessity]
Apply Corollary~\ref{fixedtop} with the Lipschitz modulus. Every
smooth map has locally Lipschitz derivative. If \eqref{div} held,
take $S=A+A$. This infinite compact set has an accumulation point
$x_0$. Suppose $f'$ is constant with value $\lambda$ on $S$.
The function
\[
                   f(x)-f(x_0)-\lambda(x-x_0)
\]
has zero jet at $x_0$ because its derivative vanishes along a
sequence tending to $x_0$, by repeated Rolle. It belongs to
$\E^{\{M\}}$ and hence vanishes identically. This would give
affine universality of $S$, contrary to Corollary~\ref{affine}.
\end{proof}

\subsection{A gauge for the step function}

Assume \eqref{convseries}. Use $U$ and $B_j$ from
Lemma~\ref{step}. For $j\ge1$ we have $B_j>0$, since otherwise
$U$ would be a polynomial and thus could not have the stated
constant parts. Set
\begin{equation}\label{gauge}
 h(0)=0,\qquad h(t)=\inf_{j\ge1}\frac{t^jM_j}{B_j}
                         \quad(t>0),\qquad \chi(t)=h(t^2).
\end{equation}
For $t$ in a compact subinterval of $(0,\infty)$ the quantities
inside the infimum tend uniformly to infinity by \eqref{little}.
Hence $h$ is locally the minimum of finitely many positive
continuous functions. At zero it tends to zero by any one of
the bounds. More precisely, for every fixed $j\ge0$,
\[
                         h(t)=o(t^j)\qquad(t\downarrow0)
\]
by using $j+1$ in the infimum. Also $h(bt)\ge b h(t)$ for
$b\ge1$ since all exponents in \eqref{gauge} are positive.
This gives strict increase and unboundedness. These properties
show that $\chi$ has all the hypotheses used in
Lemmas~\ref{charge} and \ref{pieces}.

We will choose a copy whose linear sums satisfy $(D_\chi)$.
For this it suffices to make the choices \eqref{scales} still
smaller, imposing additionally
\begin{equation}\label{flatgap}
                       s_{n+1}\le 2^{-n}h(s_n^4).
\end{equation}
The right side is always positive, and perfectness still permits
every step. Notice that for every fixed $a>0$,
\begin{equation}\label{flatestimate}
                  s_{n+1}=o(\chi(a s_n)).
\end{equation}
Indeed $s_n^4\le (a s_n)^2$ eventually. The extra square in
$\chi$ will be used again after comparing the diameters of source
pieces to pairs of points.

\subsection{A difference estimate with a finite alphabet}

\begin{lem}\label{digits}
Let $A$ be a finite-height copy constructed in
Section~\ref{coding} with the additional choice \eqref{flatgap}.
Then every finite linear sum $S\in\SSS(A)$ satisfies
$(D_\chi)$.
\end{lem}
\begin{proof}
Write $S=\sum_{\nu=1}^{b}a_\nu A$. Every member of $D=S-S$
has an expression
\[
               \sum_{j\ge1}e_js_j,\qquad e_j\in\mathcal D ,
\]
where $\mathcal D$ is the finite alphabet of sums
$\sum_{\nu=1}^b m_\nu a_\nu$ with
$m_\nu\in\{-1,0,1\}$. Indeed each path either contributes the
signed increment at a vertex or contributes zero, and the root
terms cancel. The signs may be absorbed into $\mathcal D$.
If the alphabet is a singleton the assertion is immediate.

Let $\beta$ be the smallest positive distance between distinct
letters and $B=\max_{e\in\mathcal D}|e|$. Choose $j_0$ so large
that $2B\sum_{i>j}s_i\le(\beta/2)s_j$ for $j>j_0$. For two
tail strings first differing at $j>j_0$, their evaluations
therefore differ in absolute value by a quantity between
$a s_j$ and $b' s_j$, where $a=\beta/2$ and $b'=2B+\beta/2$.
We enlarge the set of possible tail strings to
$\mathcal D^{\{j>j_0\}}$, a compact space. Its evaluation is
continuous by uniform convergence and injective by the estimate.
Taking the finitely many possible prefixes, $D$ lies in a finite
union of compact translates of this tail set.

Omit all translates not containing zero by taking $r$ sufficiently
small. In any of the remaining translates let the unique string
giving zero be fixed. Let $j$ be the first index beyond $j_0$
with $a s_j\le r$. A value in $[-r,r]$ must agree with the
zero string at all indices before $j$. Fixing its letter at $j$
leaves a set of diameter at most $b' s_{j+1}$. For sufficiently
small $r$, \eqref{flatestimate} gives
\[
                  b' s_{j+1}\le\chi(a s_j)\le\chi(r).
\]
Thus at most $|\mathcal D|$ intervals of length $\chi(r)$ per
translate suffice. This proves the claim with a finite constant
depending on the sum.
\end{proof}

\begin{rem}
The use of the enlarged tail set is harmless for differences
near zero. It would be inappropriate for proving bounded
branching, since the enlarged set can be perfect. Instead use
Theorem~\ref{main}, still valid under \eqref{flatgap}, and
Corollary~\ref{branavoid} with $\omega(t)=t$ to obtain (B) for
every sum under consideration.
\end{rem}

\subsection{Extending flat data}

\begin{proof}[Sufficiency in Theorem~\ref{output}]
Use the copy from Lemma~\ref{digits}, fix $S\in\SSS(A)$ and
assume $\diam S=D_0>0$. By that lemma and the last remark
Proposition~\ref{assign} applies with $\chi$ from \eqref{gauge}.
For $r=|y-x|$ the bound is
\[
       |g(y)-g(x)-\lambda(y-x)|
                 \le 2k\lambda c\, h((r/\kappa)^2).
\]
When $r\le\kappa^2$ the right side is at most
$2k\lambda c h(r)$. On $[\kappa^2,D_0]$, when nonempty,
the quotient $h((r/\kappa)^2)/h(r)$ is bounded by continuity
and positivity. Consequently
\begin{equation}\label{data}
       |g(y)-g(x)-\lambda(y-x)|
                 \le C_S\lambda c h(|y-x|),
\end{equation}
where $C_S$ is independent of $c,\lambda$ and the target.

On the bounded gap $(u,v)$ of length $\ell$ set
\[
 f(x)=g(u)+\lambda(x-u)
       +\big(g(v)-g(u)-\lambda\ell\big)\,
                     U\big((x-u)/\ell\big).
\]
Put $f=g$ on $S$ and use affine outer rays of slope $\lambda$.
The function agrees with the assigned values at both ends.
The perturbation from slope $\lambda$ on each gap satisfies
\begin{equation}\label{gapestimate}
    |(f-\lambda\id)^{(j)}|
       \le C_S\lambda c\,h(\ell)B_j \ell^{-j}
       \le C_S\lambda c M_j,\qquad j\ge1 .
\end{equation}
The first bound tends to zero with $\ell$ for every fixed $j$.
It is essential here to keep the first inequality even though
the second gives a uniform bound at all orders.

We check smoothness at the points of $S$. For each $j\ge1$ define
$D_j$ by the derivative of order $j$ of the perturbation on
each complementary interval and zero on $S$. These functions
are continuous. Indeed a sequence approaching a point of $S$
through gaps whose lengths tend to zero has $D_j$ tending to zero
by \eqref{gapestimate}. There are only finitely many gaps larger
than any fixed length, and at their endpoints $D_j$ vanishes
in a full one-sided neighborhood by the choice of $U$.
The outer rays pose no problem.

For $x,y\in S$, \eqref{data} gives a difference quotient of
the perturbation tending to zero as $y\to x$. If $y$ belongs
to a gap, split at the endpoint between $x$ and $y$ and use
continuity of $D_1$ on the remaining segment. Thus $D_1$ is the
actual derivative. Inductively the same argument applies to
$D_j$ with the simpler data $D_j|_S=0$, giving derivative
$D_{j+1}$. This proves smoothness and \eqref{flatzero}.

Choose $c$ small enough that
$C_S c<\min\{\eps,1/(2M_1)\}$. Then $f'\ge\lambda/2$,
and the two rays show that $f$ is onto. Formula \eqref{gapestimate}
gives \eqref{flatbound}, so $f$ satisfies \eqref{dc} on every
compact interval. A singleton sum is handled by an affine map.
\end{proof}

\begin{cor}\label{gevall}
For every compact metric space of finite height and every nonempty
perfect subset of the line one can choose one copy there with the
following property. Every finite linear sum of the copy embeds
into each positive-measure target by a single smooth diffeomorphism
for that sum and target, belonging simultaneously to every Gevrey
class of order $s>1$, with constant derivative and all higher
derivatives zero on the sum.
\end{cor}
\begin{proof}
Choose $\mu_j=j(1+\log j)^2$. The series of reciprocals converges,
and for each $s>1$ there is $C_s$ with
$\mu_j\le C_s j^s$ for all $j$. Thus
$M_j\le C_s^j(j!)^s$. Apply Theorem~\ref{output} once with this
weight.
\end{proof}

\section[Parameters and examples]{Parameters and examples}\label{parameters}

\subsection{Measurable choice at small dilations}

The selection of the initial interval in Section~\ref{placement}
gives more than one affine pair $(a,\lambda)$. In fact we can
choose the perturbation measurably for a family of such pairs
which includes all sufficiently small dilations above almost
every point of a compact target. This statement separates the
dependence of the correction on the affine parameters from the
existence of a single successful image.

\begin{prop}\label{choice}
Fix a finite list, its union $S$, exterior jet conditions and
frequency data as in Theorem~\ref{main}(3), and a compact
positive-measure target $E$. There is a Borel set
$\mathcal B\subset E\times(0,1]$ and a compact collection
$\mathcal D$ of admissible smooth Fourier densities on a common
compact subset of $\Omega$, with the following properties.
\begin{enumerate}
\item For every density point $a$ of $E$ there is
$\lambda_a>0$ such that $(a,\lambda)\in\mathcal B$ whenever
$0<\lambda\le\lambda_a$.
\item For each $(a,\lambda)\in\mathcal B$ a density $b$ can be
chosen from $\mathcal D$ as a Borel function of the pair, such
that $a+\lambda(\id+\mathcal I b)$ carries $S$ into $E$ and
satisfies the exterior jet conditions.
\item Writing $\mathcal B_\lambda=\{a:(a,\lambda)\in\mathcal B\}$,
we have $|\mathcal B_\lambda|\to |E|$ as $\lambda\downarrow0$.
\end{enumerate}
Compactness and measurability for the densities refer to uniform
convergence of every derivative. The assertion also holds in the
quasianalytic input version.
\end{prop}
\begin{proof}
Fix a sufficiently late $n_0$ in Section~\ref{placement}.
At each $n\ge n_0$ the formulae in the proof of
Proposition~\ref{interp} depend linearly and continuously on the
finite vector $(v_p)_{p\in P_n}$. Let $K_n$ be the image of its
closed box $\prod_{p\in P_n}[-\rho_n,\rho_n]$ in the space of
smooth densities. It is compact. The series map
\[
                   \prod_{n\ge n_0}K_n\longrightarrow C^\infty(\R),
                     \qquad (b_n)\longmapsto\sum b_n
\]
is continuous for the product topology and the stated topology
on the common support. Indeed its tails are uniformly bounded by
a geometric series at each fixed derivative order once the indices
exceed that order. The image $\mathcal D$ is compact and consists
entirely of admissible densities satisfying the jet requirements
on their transforms. The compact product is metrizable, and the
image is a compact metric space for the metric
\[
 d(b,c)=\sum_{j\ge0}2^{-j-1}
                           \min\{1,\|b^{(j)}-c^{(j)}\|_\infty\}.
\]

Take $\mathcal B$ to be the set of $(a,\lambda)$ in the given
domain such that the initial finite family \eqref{ind} holds
with $f_{n_0}(x)=a+\lambda x$. It is relatively closed there.
Indeed the integral of the target indicator between varying
endpoints is continuous in both endpoints, and all denominators
are positive. Part (1) is precisely the density point argument
at that stage, where every sufficiently small $\lambda$ works.
Part (3) follows by bounded convergence on $E$.

The set of triples
\[
  \mathcal G=
   \{(a,\lambda,b)\in\mathcal B\times\mathcal D:
                   a+\lambda(x+\mathcal I b(x))\in E\ \forall x\in S\}
\]
is relatively closed, as an intersection of closed conditions.
Its sections over $\mathcal B$ are nonempty by the placement
proof. We give the selection argument to clarify which topology
is used. For any compact $C\subset\mathcal D$ the set of parameters
whose section meets $C$ is closed in $\mathcal B$, by compactness
of $C$ and closedness of $\mathcal G$.

Starting with $\mathcal D$, cover each nonempty compact piece at
level $j-1$ by finitely many nonempty closed subsets of diameter
at most $2^{-j}$ in a fixed order. At each parameter take the
first such subset of the previously chosen piece still meeting the
section. This is a Borel choice at each level by the preceding
projection observation. A point fixed in advance in each piece
gives a finite-valued Borel function at that level. These functions
converge to the unique point of the nested pieces, which belongs
to the closed section. This proves (2).
\end{proof}

Thus for each small fixed $\lambda$ one may first sample an offset
from $E$ and then select a correction, with the probability of
having an available correction tending to one as the scale shrinks.
The selected correction can depend on both the offset and the
dilation.

\subsection{A convergent sequence with two kinds of sums}

For a concrete model let $A=\{0\}\cup\{s_j:j\ge1\}$ with
positive scales satisfying \eqref{scales}. The same positive
conclusion holds directly on this $A$. For completeness, to use
the proof with exactly these indices, truncate the sequence by
keeping $0,s_1,\ldots,s_n$. Every point has at most one nonzero
increment. At each step the only new choice is replacing zero by
$s_{n+1}$. A difference of two sum values uses a bounded number
of scales in signed unary expressions, so Lemma~\ref{sep} applies.
Each new value has a unique parent for all sufficiently large $n$,
and the number of possible increments at a parent is bounded by
the sum of $2^b$ over the list. Take $h_n$ to be the largest
number of unused slots, allowing $b_0-b$ extra unused slots for
a sum of length $b$. The persistence and descent in \eqref{turns}
follow as before. No enlargement of the sequence is needed.
The interpolation and placement arguments now apply verbatim.

For this one sequence we have the following three consequences.
\begin{enumerate}
\item Arbitrarily small perturbations as in \eqref{adm}, followed
by a similarity, suffice simultaneously for
\[
 A+A,\qquad A-A,\qquad
 \{\sin x+\cos y-\exp z:x,y,z\in A\}.
\]
\item There are compact targets of measure arbitrarily close to
one in $[0,1]$ excluding every affine copy of $A+A$ by
Corollary~\ref{affine}. Thus an entire perturbation can change
the answer even if it is chosen in an arbitrarily small
Schwartz neighborhood and has no low frequencies.
\item For $S=AA$ the compact set $D(S)$ is avoidable for every
fixed derivative modulus, by Theorem~\ref{mixed}. Here the
sequence is the very same one. The lower bound on derivatives
of candidate diffeomorphisms need only hold locally at zero,
as seen in Proposition~\ref{localmixed}.
\end{enumerate}

\subsection{Finite unions of different heights}

Fix any nonempty perfect $P$ and use its map $\pi$ from
Section~\ref{coding}. The sequence of compacta
$K_k=\pi(\K_k)$ has $K_k^{(k)}$ a singleton and
$K_k^{(k+1)}=\varnothing$. Any finite union of sums using
different $K_k$ and analytic inputs defined on possibly different
open intervals containing the corresponding $K_k$ has the positive
conclusion. To see this, truncate each $K_k$ separately. The
truncations are subsets of the original $K_k$ and a uniform
finite bound on the number of right turns follows from the largest
index in the finite list. The arguments of Sections~\ref{levels}
through \ref{placement} apply with this common bound.

In contrast, even the union $\bigcup_{k\ge1}K_k$ cannot be
placed by a nonconstant analytic map on an interval about its closure into certain
compact positive-measure targets. The union is dense in the whole
path image, since paths eventually taking only left steps are
dense. Containment in a compact set would carry over to its
closure. That closure is a perfect set, and
Proposition~\ref{critical} applies. This example realizes the
failure of countable simultaneity inside a single compact null
set, without introducing an interval of prescribed constant
values.

\subsection{Limits of the tests}

For sums of a fixed compact set, condition (D) is used negatively
on $D(S)$, so the proof does not supply a necessary and sufficient
criterion on an individual $S$ for its own $C^{1,\omega}$
universality. Another open distinction in these arguments concerns
mixed images. The finite configuration lives in a signed sum of
four copies and does not automatically occur in a single copy
of $F(A^d)$. Finally, the entire perturbation in the positive
construction is selected after specifying the target. The
arguments give no method for removing it from an arbitrary single
infinite pattern in the affine similarity problem.

\section*{Acknowledgment and provenance}
\markboth{References}{}
The paper builds on the finite random tree argument of Yavicoli
and Okechukwu and on the frequency construction in the earlier
two-summand paper cited below. OpenAI Codex (GPT-6) developed
the arguments under human direction, prepared the exposition
and carried out informal checks. No independent human or formal
verification is claimed.


\begin{thebibliography}{99}
\small
\addcontentsline{toc}{section}{References}

\bibitem{Bourgain}
J.~Bourgain, Construction of sets of positive measure not containing
an affine image of a given infinite structure,
\emph{Israel J. Math.} \textbf{60} (1987), 333--344.
\doi{10.1007/BF02780397}.

\bibitem{BGY}
A.~Burgin, X.~Gao and C.~H.~Yip,
The Erd\H os similarity problem for polynomials and analytic maps,
preprint (2026). \arx{2611.19824v2}.

\bibitem{deBoor}
C.~de Boor, Divided differences,
\emph{Surv. Approx. Theory} \textbf{1} (2005), 46--69.
\arx{math/0502036}.

\bibitem{Eigen}
S.~J.~Eigen, Putting convergent sequences into measurable sets,
\emph{Studia Sci. Math. Hungar.} \textbf{20} (1985), 411--412.

\bibitem{Erdos}
P.~Erd\H os, Problems,
\emph{Math. Balkanica} \textbf{4} (1974), 203--204,
Problem 4.33.7, p.~204.
\href{https://www.renyi.hu/~p_erdos/1974-27.pdf}{R\'enyi Institute scan}.

\bibitem{Falconer}
K.~J.~Falconer, On a problem of Erd\H os on sequences and measurable
sets, \emph{Proc. Amer. Math. Soc.} \textbf{90} (1984), 77--78.
\doi{10.2307/2044671}.

\bibitem{FLX}
D.-J.~Feng, C.-K.~Lai and Y.~Xiong,
Erd\H os similarity problem via bi-Lipschitz embedding,
\emph{Int. Math. Res. Not. IMRN} (2024), no.~17, 12327--12342.
\doi{10.1093/imrn/rnae167}. See also \arx{2312.01319}.

\bibitem{GLW}
J.~Gallagher, C.-K.~Lai and E.~Weber,
On a topological Erd\H os similarity problem,
\emph{Bull. Lond. Math. Soc.} \textbf{55} (2023), 1104--1119.
\doi{10.1112/blms.12776}.

\bibitem{Ganz}
D.~Ganz (contributor), The two-summand case of the Erd\H os
similarity conjecture with independent dilations,
preprint (2026). \hex{2612.05234v1}.

\bibitem{IY}
A.~Iosevich and A.~Yavicoli, The geometric case of the Erd\H os
similarity conjecture. A human exposition of the OpenAI proof,
preprint (2026). \arx{2611.02454v1}.

\bibitem{JX}
K.~Jiang and L.~Xi, The Erd\H os similarity problem for null
sequences with adjacent ratios bounded below, preprint (2026).
\arx{2610.11449v1}.

\bibitem{JL}
Y.~Jung and C.-K.~Lai, Interior of sums and continuous images
of very thin Cantor sets,
\emph{J. Lond. Math. Soc.} \textbf{114} (2026), e70789.
\doi{10.1112/jlms.70789}.

\bibitem{JLM}
Y.~Jung, C.-K.~Lai and Y.~Mooroogen,
Fifty years of the Erd\H os similarity conjecture,
\emph{Res. Math. Sci.} \textbf{12} (2025), article 9.
\doi{10.1007/s40687-025-00495-w}.

\bibitem{Kol}
M.~N.~Kolountzakis, Infinite patterns that can be avoided by
measure, \emph{Bull. London Math. Soc.} \textbf{29} (1997),
415--424. \doi{10.1112/S0024609397003056}.

\bibitem{KolC}
M.~N.~Kolountzakis, Sets of full measure avoiding Cantor sets,
\emph{Bull. Hellenic Math. Soc.} \textbf{67} (2023), 1--11.
\arx{2209.10823v2}.

\bibitem{MY}
Y.~Mooroogen and A.~Yavicoli, Toral configuration entropy and
the Erd\H os similarity conjecture, preprint (2026).
\arx{2612.43845v1}.

\bibitem{MIKRY}
N.~Mora Cuellar, A.~Iosevich, N.~Kulkarni, I.~Rojas Aravena
and A.~Yavicoli, The Erd\H os similarity conjecture for two-fold
sumsets with a geometric summand, preprint (2026).
\arx{2607.03584v2}.

\bibitem{Oke}
O.~Okechukwu, Cantor sums in sets of positive measure,
preprint (2027). \hex{2701.00776v1}.

\bibitem{Rainer}
A.~Rainer, Ultradifferentiable extension theorems. A survey,
\emph{Expo. Math.} \textbf{40} (2022), 679--757.
\doi{10.1016/j.exmath.2021.12.001}.
Theorem numbering from \arx{2107.01061v2}.

\bibitem{Ramsey}
F.~P.~Ramsey, On a problem of formal logic,
\emph{Proc. London Math. Soc.} (2) \textbf{30} (1930), 264--286.
\doi{10.1112/plms/s2-30.1.264}.

\bibitem{SY}
P.~Shmerkin and A.~Yavicoli, Full measure universality for
Cantor sets, \emph{Adv. Math.} \textbf{495} (2026), 110978.
\doi{10.1016/j.aim.2026.110978}.

\bibitem{Svetic}
R.~E.~Svetic, The Erd\H os similarity problem. A survey,
\emph{Real Anal. Exchange} \textbf{26} (2000/01), 525--539.
\doi{10.2307/44154057}.

\bibitem{Whitney}
H.~Whitney, Analytic extensions of differentiable functions defined
in closed sets, \emph{Trans. Amer. Math. Soc.} \textbf{36} (1934),
63--89. \doi{10.1090/S0002-9947-1934-1501735-3}.

\bibitem{Yav}
A.~Yavicoli, The full-measure Erd\H os similarity conjecture
for perfect sets, preprint (2026). \arx{2612.43180v1}.

\end{thebibliography}
\end{document}